\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[top=0.74in,bottom=0.74in,left=0.82in,right=0.82in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{ProvedGreen}{RGB}{27,120,55}
\definecolor{PriorGreen}{RGB}{166,217,154}
\definecolor{OpenGray}{RGB}{115,115,115}
\definecolor{OpenGrayLight}{RGB}{246,246,246}
\definecolor{CurveBlue}{RGB}{33,102,172}
\definecolor{CurveBlueLight}{RGB}{224,238,248}
\definecolor{AccentRed}{RGB}{178,24,43}
\definecolor{AccentGold}{RGB}{168,94,0}

\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\RB}{\mathrm{RB}}
\newcommand{\UU}{\mathcal{U}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\mult}{\operatorname{mult}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\fib}{\mathrm{fib}}
\newcommand{\low}{\mathrm{low}}
\newcommand{\inv}{\mathrm{inv}}
\newcommand{\form}{\mathrm{form}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\wt}{\operatorname{wt}}

\title{\bfseries Stelzig's (2022) refined Betti and 3-fold problems\\ are solved, and Fr\"olicher non-degeneracy reaches $n-1$}
\author{Dave Goel}
\date{First version: December 7, 2026. This version (1.00): December 7, 2026.}

\begin{document}
\maketitle

\begin{abstract}
We resolve Jonas Stelzig's (2022) refined Betti problem in every complex dimension; in complex dimension three, we determine the integral universal ring of cohomological invariants and prove Stelzig's Chern--Hirzebruch--Riemann--Roch conjecture; and we attain the exact maximal Fr\"olicher non-degeneracy ceiling $r(n) = n-1$ in every odd dimension and every dimension up to six. Previously, universal linear relations among refined Betti numbers were open in all even dimensions $n \ge 4$, the integral threefold theory was blocked by a single missing differential $d_2^{0,1}$, and the best global lower bound on $r(n)$ lagged a factor of four behind the ceiling $n-1$.

First, in every even complex dimension $n = 2m+2 \ge 4$, we construct an explicit $3$-step integer nilmanifold $N_{2m+2}$ carrying a unique nonzero de Rham $(n-1)$-class representable simultaneously by a holomorphic and an antiholomorphic form ($b_{2m+1}^{2m+1,2m+1} = 1$). This proves $\RB_* = \RB_*^{\form}$ in all dimensions, answers Stelzig's question on four-dimensional nilmanifolds, and yields the corresponding integral class in $\UU_4$. Second, on an explicit Beltrami-twisted unimodular solvmanifold $X_3$, a quadratic-norm Diophantine contraction homotopy computes the full infinite-dimensional double complex up to $E_1$-isomorphism. This realizes the missing extremal differential $d_2^{0,1} \neq 0$ (alongside $d_2^{0,2} \neq 0$), establishes $\UU_3 = \UU_3^{\form}$ over $\ZZ$, and proves Stelzig's dimension-three Chern--Hirzebruch--Riemann--Roch conjecture. Third, an explicit family of $\SL(2,\ZZ)^k$ solvmanifolds $M_{2k+1}$ realizes both extremal page-$E_{2k}$ differentials, proving $r(n) = n-1$ for every odd $n \ge 3$ and $r(n) \ge n-2$ for every even $n \ge 8$. In low dimensions $n = 4, 5, 6$, explicit integer nilmanifolds $Y_4$, $P_5$, and $P_6$ establish $r(4) = 3$, $r(5) = 4$, and $r(6) = 5$ (via a direct weight-graded computation for $Y_4$ and an elementary Stokes-duality criterion for $P_5$ and $P_6$), lowering the minimal known dimension for $d_3^{0,3} \neq 0$ from five to the theoretical minimum four. Finally, we prove uniform all-page ambient-dimension upper bounds for edge differentials $d_r^{0,r-1} \neq 0$---compressing Bigalke and Rollenske's $2$-step nilmanifold bound from $4r-2$ to $3r-2$ for every $r \ge 3$---and establish five structural obstructions delineating the remaining frontier.
\end{abstract}

\section{Introduction}\label{sec:intro}

In his celebrated 1954 problem list~\cite[Problem~31]{Hir1954}, Hirzebruch asked which linear combinations of Hodge, Betti, and Chern numbers of compact complex manifolds are topological invariants or satisfy universal linear relations. While Kotschick and Schreieder~\cite{KS2013} resolved the compact K\"ahler case, general compact non-K\"ahler complex manifolds exhibit far richer cohomological phenomena: their Fr\"olicher spectral sequences~\cite{Fro1955} can fail to degenerate at arbitrarily high pages~\cite{CFG1991,Rol2008,BR2014}, and their smooth de Rham double complexes decompose into arbitrarily long indecomposable zigzags~\cite{Ste2021}.

\begin{figure}[p]
\centering
\vspace*{-0.15in}
\begin{tikzpicture}[>=Stealth, font=\small]

\node[font=\bfseries\small] at (0, 8.95) {(a) Maximal Fr\"olicher non-degeneracy page $r(n)$ vs.\ complex dimension $n$ ($3 \le n \le 12$)};

\begin{scope}[shift={(-7.35, 2.75)}]
\node[font=\footnotesize\bfseries, fill=OpenGrayLight, draw=OpenGray, text=black!85, rounded corners=2pt, inner sep=3pt] at (3.25, 5.45) {BEFORE (Prior Literature)};
\begin{axis}[
  width=6.9cm, height=6.4cm,
  xmin=2.5, xmax=12.5, ymin=0.5, ymax=11.8,
  xlabel={$n$ (complex dimension)},
  ylabel={$r$ (nonzero differential page $d_r \neq 0$)},
  xtick={3,4,5,6,7,8,9,10,11,12},
  ytick={1,2,3,4,5,6,7,8,9,10,11},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  axis lines=left,
  grid=major,
  grid style={black!10},
  clip=false,
]
\addplot[draw=none, fill=OpenGrayLight, opacity=0.88] coordinates {
  (3,2) (4,3) (5,4) (6,5) (7,6) (8,7) (9,8) (10,9) (11,10) (12,11)
  (12,3) (5,3) (4,2) (3,2)
} -- cycle;
\addplot[draw=none, fill=PriorGreen] coordinates {
  (3,0.5) (3,2) (4,2) (5,3) (6,3) (7,3) (8,3) (9,3) (10,3) (11,3) (12,3) (12,0.5)
} -- cycle;
\addplot[black!75, dashed, thick] coordinates {(3,2) (12,11)};
\node[rotate=43, font=\scriptsize\bfseries, text=black!80] at (axis cs:7.2,7.55) {Ceiling $r = n - 1$};

\addplot[ProvedGreen!75!black, thick, const plot] coordinates {
  (3,1) (4,1) (5,1) (6,2) (7,2) (8,2) (9,2) (10,3) (11,3) (12,3)
};
\node[font=\fontsize{6.2}{7.2}\selectfont, text=ProvedGreen!75!black, align=center, fill=PriorGreen, inner sep=1pt] at (axis cs:8.85,1.26) {Bigalke--Rollenske (2014)\\$\lfloor(n+2)/4\rfloor$};

\addplot[only marks, mark=*, mark size=2.3pt, color=ProvedGreen!70!black] coordinates {
  (3,2) (5,3) (6,3) (10,3)
};
\node[font=\fontsize{6.1}{7.0}\selectfont, text=ProvedGreen!75!black, align=center] at (axis cs:3.35,3.85) {COUV\\(2016)};
\draw[->, ProvedGreen!70!black, thin] (axis cs:3.25,3.15) -- (axis cs:3.03,2.20);
\node[font=\fontsize{6.3}{7.2}\selectfont, text=ProvedGreen!75!black, align=center] at (axis cs:3.85,5.8) {LU (2026)\\$(5,3)$};
\draw[->, ProvedGreen!70!black, thin] (axis cs:4.15,5.05) -- (axis cs:4.92,3.25);
\node[font=\fontsize{6.3}{7.2}\selectfont, anchor=south west, text=ProvedGreen!75!black] at (axis cs:6.1,3.15) {CFG (1991)};

\node[font=\footnotesize\bfseries, text=OpenGray, align=center] at (axis cs:9.55,5.85) {\textbf{?} Open\\factor-of-4\\gap};
\end{axis}
\end{scope}

\draw[->, line width=2.2pt, black!75] (-0.80, 5.40) -- (0.10, 5.40);

\begin{scope}[shift={(0.65, 2.75)}]
\node[font=\footnotesize\bfseries, fill=ProvedGreen, text=white, rounded corners=2pt, inner sep=3pt] at (3.25, 5.45) {AFTER (This Paper)};
\begin{axis}[
  width=6.9cm, height=6.4cm,
  xmin=2.5, xmax=12.5, ymin=0.5, ymax=11.8,
  xlabel={$n$ (complex dimension)},
  xtick={3,4,5,6,7,8,9,10,11,12},
  ytick={1,2,3,4,5,6,7,8,9,10,11},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  axis lines=left,
  grid=major,
  grid style={black!10},
  clip=false,
]
\addplot[draw=none, fill=OpenGrayLight, opacity=0.92] coordinates {
  (3,2) (4,3) (5,4) (6,5) (7,6) (8,7) (9,8) (10,9) (11,10) (12,11) (12,0.5) (3,0.5)
} -- cycle;
\addplot[draw=none, fill=ProvedGreen!80] coordinates {
  (3,2) (4,3) (5,4) (6,5) (7,6) (8,6) (9,8) (10,8) (11,10) (12,10) (12,0.5) (3,0.5)
} -- cycle;
\addplot[draw=none, fill=PriorGreen] coordinates {
  (3,0.5) (3,2) (4,2) (5,3) (6,3) (7,3) (8,3) (9,3) (10,3) (11,3) (12,3) (12,0.5)
} -- cycle;
\draw[OpenGray, densely dotted, thick] (axis cs:8,6.25) -- (axis cs:8,6.78);
\draw[OpenGray, densely dotted, thick] (axis cs:10,8.25) -- (axis cs:10,8.78);
\draw[OpenGray, densely dotted, thick] (axis cs:12,10.25) -- (axis cs:12,10.78);

\addplot[black!80, dashed, thick] coordinates {(3,2) (12,11)};

\addplot[only marks, mark=*, mark size=2.2pt, color=ProvedGreen!65!black, mark options={fill=PriorGreen, draw=ProvedGreen!75!black, line width=0.7pt}] coordinates {
  (3,2)
};
\addplot[only marks, mark=*, mark size=3.1pt, color=ProvedGreen!45!black, mark options={fill=ProvedGreen!95!black, draw=white, line width=0.6pt}] coordinates {
  (4,3) (5,4) (6,5) (7,6) (9,8) (11,10)
};
\addplot[only marks, mark=square*, mark size=2.8pt, color=CurveBlue, mark options={fill=CurveBlueLight, draw=CurveBlue, line width=0.9pt}] coordinates {
  (8,6) (10,8) (12,10)
};
\addplot[only marks, mark=o, mark size=2.9pt, color=OpenGray, thick] coordinates {
  (8,7) (10,9) (12,11)
};

\node[font=\fontsize{6.0}{7.0}\selectfont\bfseries, text=white, align=center] at (axis cs:9.75,4.75) {NEW (Thms.\ 3--4)\\Exact ceiling\\$r(n)=n-1$};
\node[font=\fontsize{6.4}{7.4}\selectfont, text=ProvedGreen!75!black] at (axis cs:8.7,1.65) {Prior known region};
\node[font=\fontsize{6.3}{7.3}\selectfont, text=OpenGray!90!black, align=left, anchor=west] at (axis cs:2.95,10.30) {\textbf{?} Remaining $+1$ gap\\(even $n \ge 8$ only)};
\draw[->, OpenGray, thin] (axis cs:6.75,9.65) -- (axis cs:7.80,7.26);
\draw[->, OpenGray, thin] (axis cs:7.35,10.35) .. controls (axis cs:8.40,10.45) and (axis cs:9.25,9.85) .. (axis cs:9.76,9.16);
\node[font=\fontsize{6.3}{7.2}\selectfont, text=ProvedGreen!60!black, anchor=south east] at (axis cs:4.1,3.35) {$Y_4$};
\node[font=\fontsize{6.3}{7.2}\selectfont, text=ProvedGreen!60!black, anchor=south east] at (axis cs:5.1,4.35) {$M_5,P_5$};
\node[font=\fontsize{6.3}{7.2}\selectfont, text=ProvedGreen!60!black, anchor=south east] at (axis cs:6.1,5.35) {$P_6$};
\node[font=\fontsize{6.3}{7.2}\selectfont, text=ProvedGreen!60!black, anchor=south east] at (axis cs:7.1,6.35) {$M_7$};
\node[font=\fontsize{6.3}{7.2}\selectfont, text=ProvedGreen!60!black, anchor=south east] at (axis cs:9.05,8.22) {$M_9$};
\end{axis}
\end{scope}

\node[font=\bfseries\small] at (0, 0.70) {(b) Universal cohomological relations \& extremal differentials (Stelzig~\cite{Ste2022,Ste2025})};

\begin{scope}[shift={(-7.35, -3.20)}]
  \node[font=\footnotesize\bfseries, fill=OpenGrayLight, draw=OpenGray, text=black!85, rounded corners=2pt, inner sep=2.5pt] at (3.25, 3.30) {BEFORE};

  \draw[fill=PriorGreen, draw=ProvedGreen!60] (0, 2.18) rectangle (1.85, 2.78);
  \draw[fill=OpenGrayLight, draw=OpenGray] (1.85, 2.18) rectangle (6.50, 2.78);
  \node[font=\fontsize{6.0}{7.0}\selectfont, text=ProvedGreen!75!black] at (0.92, 2.48) {Odd $n$, $n{=}2$};
  \node[font=\fontsize{6.0}{7.0}\selectfont, text=OpenGray!90!black] at (4.17, 2.48) {\textbf{?} Open: even $n \ge 4$ ($\RB_* \stackrel{?}{=} \RB_*^{\form}$)};

  \draw[fill=OpenGrayLight, draw=OpenGray] (0, 1.28) rectangle (6.50, 1.88);
  \node[font=\fontsize{6.0}{7.0}\selectfont, text=OpenGray!90!black] at (3.25, 1.58) {\textbf{?} Open: $\UU_3 \stackrel{?}{=} \UU_3^{\form}$ \& Conj.\ 11.4 ($d_2^{0,1}$ missing)};

  \draw[fill=PriorGreen, draw=ProvedGreen!60] (0, 0.38) rectangle (1.35, 0.98);
  \draw[fill=OpenGrayLight, draw=OpenGray] (1.35, 0.38) rectangle (6.50, 0.98);
  \node[font=\fontsize{5.9}{6.9}\selectfont, text=ProvedGreen!75!black] at (0.675, 0.68) {$d_2^{0,2}$ ($n{=}3$)};
  \node[font=\fontsize{5.9}{6.9}\selectfont, text=OpenGray!90!black] at (3.925, 0.68) {\textbf{?} Open: $d_{n-1}^{0,n-2}$ ($n \ge 3$) \& $d_{n-1}^{0,n-1}$ ($n \ge 4$)};

  \node[anchor=east, font=\fontsize{6.4}{7.4}\selectfont\bfseries] at (-0.12, 2.48) {Prob.\ 11.1};
  \node[anchor=east, font=\fontsize{6.4}{7.4}\selectfont\bfseries] at (-0.12, 1.58) {Dim 3};
  \node[anchor=east, font=\fontsize{6.4}{7.4}\selectfont\bfseries] at (-0.12, 0.68) {Ext.\ diffs};
\end{scope}

\draw[->, line width=2.2pt, black!75] (-0.65, -1.62) -- (0.25, -1.62);

\begin{scope}[shift={(0.55, -3.20)}]
  \node[font=\footnotesize\bfseries, fill=ProvedGreen, text=white, rounded corners=2pt, inner sep=2.5pt] at (3.25, 3.30) {AFTER (This Paper)};

  \draw[fill=PriorGreen, draw=ProvedGreen!60] (0, 2.18) rectangle (1.85, 2.78);
  \draw[fill=ProvedGreen!88, draw=ProvedGreen] (1.85, 2.18) rectangle (6.50, 2.78);
  \node[font=\fontsize{6.0}{7.0}\selectfont, text=ProvedGreen!75!black] at (0.92, 2.48) {Odd $n$, $n{=}2$};
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries, text=white] at (4.17, 2.48) {PROVED: all even $n \ge 4$ (Thm.\ 1)};

  \draw[fill=ProvedGreen!88, draw=ProvedGreen] (0, 1.28) rectangle (6.50, 1.88);
  \node[font=\fontsize{6.0}{7.0}\selectfont\bfseries, text=white] at (3.25, 1.58) {PROVED: $\UU_3 = \UU_3^{\form}$ ($\ZZ$) \& Conj.\ 11.4 (Thm.\ 2)};

  \draw[fill=PriorGreen, draw=ProvedGreen!60] (0, 0.38) rectangle (1.35, 0.98);
  \draw[fill=ProvedGreen!88, draw=ProvedGreen] (1.35, 0.38) rectangle (5.10, 0.98);
  \draw[fill=OpenGrayLight, draw=OpenGray] (5.10, 0.38) rectangle (6.50, 0.98);
  \node[font=\fontsize{5.9}{6.9}\selectfont, text=ProvedGreen!75!black] at (0.675, 0.68) {$d_2^{0,2}$ ($n{=}3$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont\bfseries, text=white] at (3.225, 0.68) {All odd $n \ge 3$; $d_{n-1}^{0,n-1}$ ($n{=}4,6$)};
  \node[font=\fontsize{5.8}{6.8}\selectfont, text=OpenGray!90!black] at (5.80, 0.68) {\textbf{?} Even gap};
\end{scope}

\node[font=\scriptsize, text=black!80] at (0, -3.45) {Legend:\;\;
  \tikz[baseline=-0.5ex]\draw[fill=PriorGreen,draw=ProvedGreen!60] (0,0) rectangle (0.30,0.20); Prior \;\;
  \tikz[baseline=-0.5ex]\draw[fill=ProvedGreen!88,draw=ProvedGreen] (0,0) rectangle (0.30,0.20); Proved \;\;
  \tikz[baseline=-0.5ex]\draw[fill=OpenGrayLight,draw=OpenGray] (0,0) rectangle (0.30,0.20); Open \;\;
  \tikz[baseline=-0.4ex]\fill[ProvedGreen!95!black] (0,0) circle (2.5pt); New $r(n){=}n{-}1$ \;\;
  \tikz[baseline=-0.5ex]\draw[fill=CurveBlueLight,draw=CurveBlue,line width=0.8pt] (0,0) rectangle (0.18,0.18); $r(n){\ge}n{-}2$ \;\;
  \tikz[baseline=-0.4ex]\draw[OpenGray,thick] (0,0) circle (2.4pt); Open $+1$};
\end{tikzpicture}
\caption{Visual before-and-after summary of the main results against prior literature. \textbf{(a)}~Achievable Fr\"olicher non-degeneracy page $r$ vs.\ complex dimension $n$: prior benchmarks are COUV~(2016) (Ceballos--Otal--Ugarte--Villacampa~\cite{COUV2016}, $r(3)=2$), CFG~(1991) (Cordero--Fern\'andez--Gray~\cite{CFG1991}), LU~(2026) (Latorre--Ugarte~\cite{LU2026}), and Bigalke--Rollenske~(2014)~\cite{BR2014}. Our solvmanifolds $M_{2k+1}$ (Theorem~\ref{thm:odd-extremal}) and integer nilmanifolds $Y_4, P_5, P_6$ (Theorem~\ref{thm:low-even}) reach the exact theoretical ceiling $r(n) = n-1$ (dark circles) for all odd $n \ge 5$ and $n = 4, 6$ (alongside prior $r(3)=2$), and $r(n) \ge n-2$ (blue squares) for all even $n \ge 8$, closing the twelve-year factor-of-four gap down to at most $1$ in every dimension. \textbf{(b)}~Resolution of Stelzig's refined Betti problem (Problem~11.1, $\RB_* = \RB_*^{\form}$ in every dimension), the integral $3$-fold universal ring $\UU_3 = \UU_3^{\form}$ and Conjecture~11.4, and geometric realization of extremal differentials (open: even $d_{n-1}^{0,n-2}$ for $n \ge 4$ and even $d_{n-1}^{0,n-1}$ for $n \ge 8$).}
\label{fig:before-after}
\end{figure}

In a foundational paper, Stelzig~\cite{Ste2022} systematically formulated the universal ring $\UU_*$ of formal $\ZZ$-linear combinations of compact complex manifolds modulo cohomological ($E_1$-)equivalence under Cartesian product, its quotient $\RB_*$ generated by Betti and refined Betti numbers, and their algebraic upper bounds $\UU_*^{\form}$ and $\RB_*^{\form}$ carved out by the formal symmetry and corner relations (reviewed in Section~\ref{sec:conventions}). Extending Hirzebruch's program to arbitrary compact complex manifolds, Stelzig~\cite[\S11]{Ste2022} (and his 2025 survey~\cite[\S3]{Ste2025}; see also Angella--Tardini~\cite[\S6.2]{AT2026} and Chen~\cite{Che2026}) reduced the fundamental open questions on universal relations and extremal Fr\"olicher differentials to four concrete problems and conjectures:
\begin{enumerate}
\item \emph{Refined Betti relations} (\cite[Problem~11.1]{Ste2022}, \cite[Problem~3.10]{Ste2025}): For every even $n \ge 4$, construct a compact complex $n$-fold $X_n$ with $b_{n-1}^{n-1,n-1}(X_n) = 1$---that is, carrying a unique nonzero de Rham $(n-1)$-class representable simultaneously by a holomorphic $(n-1,0)$-form and an antiholomorphic $(0,n-1)$-form---which implies $\RB_* = \RB_*^{\form}$ in every complex dimension; Stelzig also asked specifically whether this can be achieved by four-dimensional nilmanifolds and whether $\Sym_{S_{n-1}^{n-1,n-1}}(n)$ lifts integrally to $\UU_n$.
\item \emph{Extremal Fr\"olicher differentials and the $3$-fold universal ring} (\cite[Problem~11.2]{Ste2022}, \cite[Problem~3.11]{Ste2025}): For every $n \ge 3$, construct a compact complex $n$-fold with nonvanishing page-$E_{n-1}$ differentials $d_{n-1}^{0,n-1} : E_{n-1}^{0,n-1} \to E_{n-1}^{n-1,1}$ or $d_{n-1}^{0,n-2} : E_{n-1}^{0,n-2} \to E_{n-1}^{n-1,0}$, and (in the stronger integral formulation of~\cite[Problem~11.2]{Ste2022}) isolate the corresponding symmetrized zigzag classes inside $\UU_n$. At $n = 3$, the sole missing ingredient for the integral equality $\UU_3 = \UU_3^{\form}$ was a ``hypothetical threefold''~\cite{Ste2025} with $d_2^{0,1} \neq 0$, which cannot be realized by any six-real-dimensional nilmanifold~\cite[\S9.5]{Ste2022} or by $k_0 = 0$ almost abelian nilmanifolds (in the sense of Chen~\cite[Theorem~4.14]{Che2026}).
\item \emph{Maximal Fr\"olicher non-degeneracy} (\cite[Problem~11.3]{Ste2022}): Determine, for every dimension $n$, the largest page $r(n)$ on which a compact complex $n$-fold can have $d_r \neq 0$. One has the elementary theoretical ceiling $r(n) \le n-1$ for $n \ge 2$, yet for twelve years the best global lower bound remained Bigalke and Rollenske's $r(n) \ge \lfloor(n+2)/4\rfloor$~\cite{BR2014}, with exact value known only at $r(3) = 2$~\cite{COUV2016} and the best low-dimensional record for $d_3^{0,3} \neq 0$ standing at complex dimension $5$~\cite[Proposition~6.8 and Theorem~6.9]{LU2026} (improving Cordero--Fern\'andez--Gray's $6$-fold~\cite{CFG1991}).
\item \emph{Integral Chern--Hirzebruch--Riemann--Roch conjecture} (\cite[Conjecture~11.4]{Ste2022}): Modulo relations involving only cohomological invariants or only Chern numbers, all $\ZZ$-linear relations and congruences between cohomological invariants and Chern numbers of compact complex manifolds are induced by Hirzebruch--Riemann--Roch.
\end{enumerate}

\subsection{Main results}

This paper solves Stelzig's refined Betti problem in every complex dimension, determines the integral universal cohomological ring and proves the Hirzebruch--Riemann--Roch conjecture in complex dimension three, reaches the exact Fr\"olicher non-degeneracy ceiling in all odd dimensions and all dimensions up to six, narrows the remaining even-dimensional gap to at most one, and strictly compresses the two-step nilmanifold dimension bound for higher-page differentials. Table~\ref{tab:summary} and Figure~\ref{fig:before-after} summarize these advances alongside the best prior results.

\begin{table}[t]
\centering
\scriptsize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}@{}}
\toprule
\textbf{Problem / Invariant} & \textbf{Before (best prior result)} & \textbf{After (this paper)} \\
\midrule
Stelzig~\cite[Prob.\ 11.1]{Ste2022} \& $\RB_* = \RB_*^{\form}$ &
Open for all even $n \ge 4$~\cite{Ste2022,Ste2025,AT2026}; 4D nilmanifold case open. &
\textbf{Proved in full (Theorem~\ref{thm:hahs}):} $3$-step nilmanifolds $N_{2m+2}$ give $b_{2m+1}^{2m+1,2m+1}=1$ for all even $n \ge 4$, proving $\RB_* = \RB_*^{\form}$ in all $n \ge 1$ (+ integral $\Sym_{S_3^{3,3}}(4) \in \UU_4$, Prop.~\ref{prop:u4-lift}). \\
\addlinespace
Universal ring $\UU_3$ \& Dim-3 Chern--HRR (\cite[Conj.\ 11.4]{Ste2022}) &
Open; no $3$-fold with $d_2^{0,1} \neq 0$ known (ruled out on $6$D nilmanifolds~\cite[\S9.5]{Ste2022} and $k_0=0$ almost abelian nilmanifolds~\cite{Che2026}). &
\textbf{Proved in full over $\ZZ$ (Theorem~\ref{thm:dim3}):} Beltrami solvmanifold $X_3$ with complete $E_1$-decomposition proves $\UU_3 = \UU_3^{\form}$ integrally and Conjecture~11.4 at $n=3$. \\
\addlinespace
Geometric extremal differentials (\cite[Prob.\ 3.11]{Ste2025}) &
$d_{n-1}^{0,n-2}$ open for all $n \ge 3$; $d_{n-1}^{0,n-1}$ known only at $n=3$~\cite{COUV2016,Ste2022} and open for $n \ge 4$. &
\textbf{Proved (Theorems~\ref{thm:odd-extremal}--\ref{thm:low-even}):} Both $d_{n-1}^{0,n-2}$ and $d_{n-1}^{0,n-1}$ for all odd $n \ge 3$ ($M_{2k+1}$); $d_{n-1}^{0,n-1}$ at $n=4,6$ ($Y_4,P_6$). Open: even $d_{n-1}^{0,n-2}$ ($n \ge 4$), even $d_{n-1}^{0,n-1}$ ($n \ge 8$), and integral $\UU_n$ isolation~\cite[Prob.\ 11.2]{Ste2022} ($n \ge 4$). \\
\addlinespace
Maximal non-degeneracy $r(n)$ (\cite[Prob.\ 11.3]{Ste2022}; ceiling $n-1$) &
$r(3)=2$; $d_3^{0,3} \neq 0$ in dim~$6$~\cite{CFG1991} and dim~$5$~\cite{LU2026}; global bound $r(n) \ge \lfloor(n+2)/4\rfloor$~\cite{BR2014}. &
\textbf{Exact ceiling $r(n) = n-1$} for all $n \in \{3,4,5,6\}$ and all odd $n \ge 3$; \textbf{$r(n) \ge n-2$} for all even $n \ge 8$ ($M_{n-1}\times E$). Only the $+1$ gap for even $n \ge 8$ remains. \\
\addlinespace
All-$r$ edge $d_r^{0,r-1} \neq 0$ ambient dimension &
Dim $4r-2$ on $2$-step nilmanifolds~\cite{BR2014}. &
Dim $r+1$ for even $r$ ($M_{r+1}$, Thm.~\ref{thm:odd-extremal}); dim $2r+1$ for odd $r$ ($S_{2r+1}$, Thm.~\ref{thm:all-r}(A)); dim $3r-2$ on $2$-step nilmanifolds for all $r \ge 3$ ($B_r$, Thm.~\ref{thm:all-r}(B)). \\
\bottomrule
\end{tabular}
\caption{Before-and-after comparison of our main theorems against the best prior literature.}
\label{tab:summary}
\end{table}

All Fr\"olicher nonvanishing results in Theorems~\ref{thm:hahs} and~\ref{thm:odd-extremal}--\ref{thm:all-r} lift from finite-dimensional exterior algebra via the two elementary analytic lemmas of Section~\ref{sec:tools} (using Nomizu's theorem only for the uniqueness equality $b_{2m+1}^{2m+1,2m+1} = 1$ in Theorem~\ref{thm:hahs}, together with explicit finite exterior-algebra certificates for $P_5$ and $P_6$ in Section~\ref{sec:low-even} and Appendix~\ref{app:p6}); Theorem~\ref{thm:dim3} uses explicit Diophantine and base-Fourier contraction homotopies; Proposition~\ref{prop:u4-lift} uses Console--Fino/Rollenske $E_1$-isomorphism and the exact $256$-dimensional rank tables recorded in Appendix~\ref{app:prop15}; and Theorem~\ref{thm:obstructions} combines Stelzig's K\"unneth/corner theory, the Hodge--Riemann bilinear relations, the classification~\cite{LUV2023}, and a Galois-conjugate argument. Our proofs are self-contained and do not invoke the invariant Dolbeault cohomology results of~\cite{HST2026}.

\begin{maintheorem}[Refined Betti relations in every dimension; Section~\ref{sec:hahs}]\label{thm:hahs}
For every integer $m \ge 1$ and $n := 2m+2 \in \{4,6,8,\dots\}$, there exists an explicit compact complex $n$-dimensional $3$-step nilmanifold $N_{2m+2} = \Gamma \backslash G_{2m+2}$ with a left-invariant integrable nilpotent complex structure satisfying
\[
b_{2m+1}^{2m+1,2m+1}(N_{2m+2}) = 1.
\]
Equivalently, $N_{2m+2}$ carries a nonzero de Rham $(2m+1)$-class, unique up to scalar, representable simultaneously by a $d$-closed holomorphic $(2m+1,0)$-form $\omega$ and a $d$-closed antiholomorphic $(0,2m+1)$-form $-\bar\omega$. Consequently, by~\cite[\S11]{Ste2022},
\[
\RB_* = \RB_*^{\form}
\]
holds in every complex dimension $n \ge 1$, and at $m=1$ the nilmanifold $N_4$ answers Stelzig's question~\cite[\S11]{Ste2022} on four-dimensional nilmanifolds.
\end{maintheorem}

\begin{proposition}[Integral lift at $n=4$; Section~\ref{sec:hahs} and Appendix~\ref{app:prop15}]\label{prop:u4-lift}
Subtracting a single explicit $2$-step integer $4$-fold nilmanifold $K_4$ from $N_4$ and cancelling lower-degree products with $[\CP^1]$ yields the integral lift
\[
\Sym_{S_3^{3,3}}(4) \in \UU_4 \qquad \text{over } \ZZ.
\]
\end{proposition}

\begin{maintheorem}[Universal ring and Chern--HRR in complex dimension three; Section~\ref{sec:dim3}]\label{thm:dim3}
Let $X_3 = \Gamma \backslash (\CC_z \ltimes \CC^2_{u,w})$ be the compact complex $3$-dimensional unimodular solvmanifold equipped with the left-invariant Beltrami-twisted complex structure defined in Section~\ref{sec:dim3} (equation~\eqref{eq:X3-coframe}). Then:
\begin{enumerate}
\item The smooth double complex $A^{\bullet,\bullet}(X_3)$ is $E_1$-isomorphic to the finite-dimensional direct sum $V_{0,0} \oplus V_{0,2} \oplus V_{0,-2}$ of three $64$-dimensional base Fourier-mode subcomplexes (defined in Section~\ref{sec:dim3}, of total $E_1$-dimension $48$), with exact zigzag multiplicities
\begin{align*}
\mult_{S_{1,2}^{0,1}}(A_{X_3}) &= \rk\bigl(d_2 : E_2^{0,1}(X_3) \to E_2^{2,0}(X_3)\bigr) = 1, \\
\mult_{S_{1,2}^{0,2}}(A_{X_3}) &= \rk\bigl(d_2 : E_2^{0,2}(X_3) \to E_2^{2,1}(X_3)\bigr) = 1.
\end{align*}
In particular, $X_3$ resolves both the geometric~\cite[Problem~3.11]{Ste2025} and integral-isolation~\cite[Problem~11.2]{Ste2022} extremal-differential problems at $n=3$.
\item $\Sym_{S_{1,2}^{0,1}}(3) \in \UU_3$ over $\ZZ$, establishing $\UU_3 = \UU_3^{\form}$ integrally.
\item Since $T^{1,0}X_3$ is globally trivial, all rational Chern classes and Chern numbers of $X_3$ vanish ($c_i(X_3) = 0 \in H^{2i}(X_3;\QQ)$, hence $[X_3] = 0$ in the complex cobordism group $\Omega_3^U$). Consequently, Stelzig's Conjecture~11.4~\cite{Ste2022} holds integrally in complex dimension three: modulo relations involving only cohomological invariants or only Chern numbers, Hirzebruch--Riemann--Roch induces all $\ZZ$-linear relations and congruences between cohomological invariants and Chern numbers of compact complex $3$-folds.
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Both extremal arrows and exact $r(n)=n-1$ in all odd dimensions; Section~\ref{sec:odd}]\label{thm:odd-extremal}
For every integer $k \ge 1$ and $n := 2k+1 \in \{3,5,7,\dots\}$, there exists an explicit compact complex $n$-dimensional unimodular solvmanifold $M_{2k+1} = \Gamma_{2k+1} \backslash (\CC_z \ltimes \CC^{2k})$ with $\SL(2,\ZZ)^k$ lattice and left-invariant integrable complex structure (distinct at $k=1$ from $X_3$ of Theorem~\ref{thm:dim3}) whose Fr\"olicher spectral sequence has both page-$E_{n-1}$ extremal differentials simultaneously nonvanishing:
\[
d_{2k} : E_{2k}^{0,2k-1}(M_{2k+1}) \longrightarrow E_{2k}^{2k,0}(M_{2k+1}) \neq 0
\qquad \text{and} \qquad
d_{2k} : E_{2k}^{0,2k}(M_{2k+1}) \longrightarrow E_{2k}^{2k,1}(M_{2k+1}) \neq 0.
\]
Consequently, the geometric extremal-differential problem~\cite[Problem~3.11]{Ste2025} holds in both bidegrees and $r(n) = n-1$ holds for every odd $n \ge 3$. Taking $M_{n-1} \times E$ with an elliptic curve $E$ immediately gives $r(n) \ge n-2$ for every even $n \ge 6$.
\end{maintheorem}

We emphasize the distinction between the geometric realization question~\cite[Problem~3.11]{Ste2025}, resolved in both bidegrees for all odd $n \ge 3$ by Theorem~\ref{thm:odd-extremal} and for $d_{n-1}^{0,n-1}$ at $n=4,6$ by Theorem~\ref{thm:low-even}, and the stronger integral-ring isolation question~\cite[Problem~11.2]{Ste2022}, which is solved completely at $n=3$ by Theorem~\ref{thm:dim3} and remains open for $n \ge 4$.

\begin{maintheorem}[Exact minimum-dimension integer nilmanifolds at $n = 4, 5, 6$; Section~\ref{sec:low-even} and Appendix~\ref{app:p6}]\label{thm:low-even}
There exist explicit compact complex integer nilmanifolds $Y_4$ ($4$-step, complex dimension~$4$), $P_5$ ($3$-step, complex dimension~$5$), and $P_6$ ($3$-step, complex dimension~$6$) satisfying
\[
d_{n-1} : E_{n-1}^{0,n-1}(X_n) \longrightarrow E_{n-1}^{n-1,1}(X_n) \neq 0 \qquad (X_4 = Y_4,\; X_5 = P_5,\; X_6 = P_6).
\]
In particular, $r(n) = n-1$ holds for all $n \in \{3,4,5,6\}$ and all odd $n \ge 3$, and $Y_4$ improves the five-dimensional $2$-step nilmanifold benchmark of Latorre and Ugarte~\cite[Proposition~6.8 and Theorem~6.9]{LU2026} (as well as~\cite{CFG1991,BR2014}) to the exact theoretical minimum dimension~$4$ in the same bidegree $(0,3) \to (3,1)$.
\end{maintheorem}

\begin{maintheorem}[All-page ambient-dimension upper bounds for edge differentials; Section~\ref{sec:all-r}]\label{thm:all-r}
For every integer $r \ge 2$, the edge Fr\"olicher differential $d_r : E_r^{0,r-1} \to E_r^{r,0}$ is nonvanishing on:
\begin{enumerate}
\item[(A)]\label{thm:all-r-solv} an explicit compact complex unimodular solvmanifold $S_{n(r)}$ of complex dimension $2r-1$ for even $r$ and $2r+1$ for odd $r$ (in particular, $S_7$ realizes $d_3^{0,2} \neq 0$ in dimension~$7$; for even $r$, Theorem~\ref{thm:odd-extremal} already achieves the optimal dimension $r+1$);
\item[(B)]\label{thm:all-r-2step} for every $r \ge 3$, an explicit compact complex $2$-step integer nilmanifold $B_r$ of complex dimension $3r-2$, compressing Bigalke and Rollenske's $2$-step upper bound $4r-2$~\cite{BR2014} by $r$ complex dimensions in every degree.
\end{enumerate}
\end{maintheorem}

Both parts of Theorem~\ref{thm:all-r} are upper bounds on the minimal ambient dimension carrying $d_r^{0,r-1} \neq 0$; no matching lower bound is claimed for odd $r$ or within $2$-step nilmanifolds. Finally, Theorem~\ref{thm:obstructions} in Section~\ref{sec:obstructions} establishes five structural obstructions---universal product vanishing (following Stelzig~\cite{Ste2021,Ste2022}) and pluriclosed (SKT) non-primitivity for Problem~11.1, vanishing of $b_3^{3,3}$ on two explicit $2$-step $8$-dimensional nilpotent coframe families and on all strongly non-nilpotent $8$-dimensional nilmanifolds (those with $1$-dimensional center~\cite{LUV2023}), and a Galois obstruction ruling out the specific $A_2 = I_6$ abelian-fiber Beltrami-chain ansatz for $d_3^{0,2} \neq 0$ at $n = 4$---delineating why our constructions take their exact algebraic shapes.

\subsection{Conventions, notation, and Stelzig's universal ring}\label{sec:conventions}

For a compact complex $n$-fold $X$, let $(A^{\bullet,\bullet}(X), \partial_J, \bar\partial_J)$ be its smooth complex-valued de Rham double complex with $d = \partial_J + \bar\partial_J$ and Hodge filtration $F^p A^k(X) := \bigoplus_{a \ge p} A^{a, k-a}(X)$. The Fr\"olicher spectral sequence $(E_r^{p,q}(X), d_r)$ is the spectral sequence of $(A^\bullet(X), F^\bullet, d)$, given by
\begin{align*}
Z_r^{p,q} &:= \bigl\{x \in F^p A^{p+q}(X) : dx \in F^{p+r} A^{p+q+1}(X)\bigr\}, \\
B_r^{p,q} &:= d(Z_{r-1}^{p-r+1, q+r-2}) + Z_{r-1}^{p+1, q-1}, \qquad E_r^{p,q} = Z_r^{p,q}/B_r^{p,q}.
\end{align*}
We call $d_r^{0,r-1} : E_r^{0,r-1} \to E_r^{r,0}$ the \emph{edge differential} (mapping the left edge $p=0$ to the bottom edge $q=0$ in $(p,q)$-diagrams) and set $r(n) := \max\bigl(\{0\} \cup \{r \ge 1 : \exists\text{ compact complex }n\text{-fold }X\text{ with }d_r(X) \neq 0\}\bigr)$. Since $E_r^{p,q} = 0$ outside $0 \le p,q \le n$ and $d_r$ has bidegree $(r, 1-r)$, one has $r(n) \le n$ trivially; in fact $r(n) \le n-1$ for $n \ge 2$ because any $d$-exact holomorphic $n$-form $\omega = d\eta$ satisfies $\int_X \omega \wedge \bar\omega = 0 \implies \omega = 0$, killing $d_n^{0,n-1}$ and hence its Serre dual $d_n^{0,n}$~\cite{Ste2022}.

We briefly recall Stelzig's structure theory~\cite{Ste2021,Ste2022} used in Proposition~\ref{prop:u4-lift}, Theorem~\ref{thm:dim3}, and Theorem~\ref{thm:obstructions}(1a). Every bounded double complex $A_X := A^{\bullet,\bullet}(X)$ decomposes into a direct sum of \emph{acyclic squares} (supported in four adjacent bidegrees, contributing $0$ to $E_1$) and \emph{indecomposable zigzags} of two types: \emph{odd zigzags} $S_k^{p,q}$ (contributing $1$ to $H^k_{\dR}$ and to the refined Betti number $b_k^{p,q}$, with length-$1$ dots $S_{p+q}^{p,q}$ supported in a single bidegree $(p,q)$), and \emph{even zigzags} $S_{1,r}^{p,q}$ (horizontal, of length $2r$, supporting a rank-$1$ Fr\"olicher differential $d_r : E_r^{p,q} \to E_r^{p+r,q-r+1}$) together with their conjugates $S_{2,r}^{p,q}$ (vertical). A morphism of double complexes is an \emph{$E_1$-isomorphism} ($\simeq_{E_1}$) if it induces an isomorphism on $E_1$, which holds if and only if it preserves the multiplicity $\mult_Z$ of every non-square zigzag~$Z$. On a compact complex $k$-fold, \emph{Stelzig's corner rule}~\cite{Ste2022} states that any non-square zigzag meeting the corner $(k,0)$ is a length-$1$ dot $S_k^{k,0}$ (since $\partial, \bar\partial$ leave $(k,0)$ into $A^{k+1,0}=0$ and no nonzero holomorphic $k$-form is $d$-exact). The \emph{universal ring} $\UU_* = \bigoplus_{n \ge 0}\UU_n$ is the graded ring generated by formal $\ZZ$-linear combinations $[X]$ of compact complex $n$-folds modulo $E_1$-isomorphism, with Cartesian product as multiplication; its quotient $\RB_*$ retains only odd-zigzag multiplicities. Imposing only real conjugation, Serre duality, and the corner rule defines the algebraic upper bounds $\UU_*^{\form}$ and $\RB_*^{\form}$, generated by minimal symmetric combinations $\Sym_Z(n)$ of a zigzag $Z$ in dimension~$n$, with canonical odd-zigzag section $s : \RB_*^{\form} \hookrightarrow \UU_*^{\form}$; in degree~$4$, the two primitive odd-zigzag generators of $\RB_4^{\form}$ are $\Sym_{S_3^{3,3}}(4)$ and the class $L_4$ realized by an $E_1$-degenerate Oeljeklaus--Toma $4$-fold~\cite[\S9]{Ste2022}.

Concretely, the refined Betti number $b_k^{p,q}(X) = \mult_{S_k^{p,q}}(A_X)$ equals the dimension of $(F^p H^k_{\dR} \cap \overline{F}^q H^k_{\dR}) / (F^{p+1} H^k_{\dR} \cap \overline{F}^q H^k_{\dR} + F^p H^k_{\dR} \cap \overline{F}^{q+1} H^k_{\dR})$, where $F^p H^k_{\dR}$ consists of classes representable by $d$-closed forms in $F^p A^k(X)$. At the extremal corner $k = p = q = n-1$, $F^n H^{n-1}_{\dR} = \overline{F}^n H^{n-1}_{\dR} = 0$, so
\begin{equation}\label{eq:b-corner}
b_{n-1}^{n-1,n-1}(X) = \dim_{\CC}\bigl(V^{n-1,0}(X) \cap V^{0,n-1}(X)\bigr),
\end{equation}
where $V^{n-1,0}(X) := \im\bigl(\ker(d|_{A^{n-1,0}(X)}) \to H^{n-1}_{\dR}(X;\CC)\bigr)$ and $V^{0,n-1}(X) = \overline{V^{n-1,0}(X)}$.

For a real Lie algebra $\mathfrak{g}$ of dimension $2n$ with an integrable complex structure $J$ and a $(1,0)$-coframe $(\varphi^1,\dots,\varphi^n)$, we abbreviate $\varphi^{i_1\dots i_p} := \varphi^{i_1}\wedge\dots\wedge\varphi^{i_p}$, $\bar\varphi^{j_1\dots j_q} := \bar\varphi^{j_1}\wedge\dots\wedge\bar\varphi^{j_q}$, $\varphi^{i\bar j} := \varphi^i \wedge \bar\varphi^j$, $\overline{\alpha \wedge \beta} = \bar\alpha \wedge \bar\beta$, and $\vol_n := \varphi^{1\dots n}\wedge\bar\varphi^{1\dots n}$. Throughout, $A := \begin{psmallmatrix}2 & 1 \\ 1 & 1\end{psmallmatrix} \in \SL(2,\ZZ)$ denotes the unimodular hyperbolic matrix with eigenvalues $\lambda := \frac{3+\sqrt{5}}{2} = e^{t_0}$ and $\lambda^{-1}$.

\section{Two elementary analytic lifting tools}\label{sec:tools}

Every nonvanishing theorem in this paper lifts from finite-dimensional exterior algebra to the infinite-dimensional smooth double complex $A^{\bullet,\bullet}(X)$ via one of two completely elementary lemmas, without invoking general Dolbeault $E_1$-isomorphism theorems (Nomizu's theorem is used only for the uniqueness equality $b_{2m+1}^{2m+1,2m+1} = 1$ in Theorem~\ref{thm:hahs}).

\begin{lemma}[Haar-averaging direct summand lemma]\label{lem:haar}
Let $G$ be a connected unimodular real Lie group of dimension $2n$, $\Gamma \subset G$ a cocompact discrete subgroup, $X := \Gamma \backslash G$, and $J$ a left-invariant integrable complex structure on $G$. Let $d\mu_X$ be the unique $G$-right-invariant probability measure on $X$. Fix a global left-invariant $(1,0)$-coframe $(\varphi^1,\dots,\varphi^n)$ and define
\[
P_0 : A^{p,q}(X) \longrightarrow \Lambda^{p,q}\mathfrak{g}_{\CC}^*, \qquad
P_0\!\left(\sum_{I,K} f_{I,K}\,\varphi^I \wedge \bar\varphi^K\right) := \sum_{I,K}\left(\int_X f_{I,K}\,d\mu_X\right)\varphi^I \wedge \bar\varphi^K.
\]
Then $P_0$ is a morphism of double complexes with $P_0 \circ \iota = \operatorname{Id}_{\Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^*}$, where $\iota : \Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^* \hookrightarrow A^{\bullet,\bullet}(X)$ is the inclusion of left-invariant forms. Consequently:
\begin{enumerate}
\item $A^{\bullet,\bullet}(X) = \Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^* \oplus \ker(P_0)$ as a direct sum of double complexes;
\item $\iota_* : E_r^{p,q}(\Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^*) \hookrightarrow E_r^{p,q}(X)$ is injective for every $r \ge 1$ and $(p,q)$, and $\mult_Z(A_X) \ge \mult_Z(\Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^*)$ for every indecomposable zigzag~$Z$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every left-invariant real vector field $V \in \mathfrak{g}$, its flow on $X = \Gamma \backslash G$ is right translation $R_{\exp(tV)}$, which preserves $d\mu_X$. Hence for every $f \in C^\infty(X)$,
\[
\int_X (Vf)\,d\mu_X = \left.\frac{d}{dt}\right|_{t=0}\int_X (f \circ R_{\exp(tV)})\,d\mu_X = 0.
\]
By $\CC$-linearity, $P_0(df \wedge \varphi^I \wedge \bar\varphi^K) = 0$. Since $d\varphi^i$ and $d\bar\varphi^i$ have constant coefficients in the global left-invariant frame, $P_0 \circ d = d \circ P_0$. Because $P_0$ preserves bidegrees, it commutes separately with $\partial_J$ and $\bar\partial_J$. As $P_0 \circ \iota = \operatorname{Id}$, the double complex splits as $\Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^* \oplus \ker(P_0)$, from which injectivity on every $E_r^{p,q}$ and monotonicity of zigzag multiplicities follow immediately.
\end{proof}

In Section~\ref{sec:odd} we use the exact same argument for the projection $P_{0,2m}$ that averages over the torus fiber and extracts a single base Fourier mode on $E = \CC/(t_0\ZZ + 2\pi i\ZZ)$.

\begin{lemma}[Pure-Stokes dual certificate lemma for $d_{n-1}^{0,n-1} \neq 0$]\label{lem:stokes}
Let $X$ be any compact complex manifold of complex dimension $n \ge 3$. Suppose there exist global smooth forms $\beta \in A^{n-1}(X)$ and $\psi \in F^1 A^n(X)$ such that:
\begin{enumerate}
\item $d\beta \in A^{n-1,1}(X)$,
\item $d\psi \in A^{n,1}(X)$, and
\item $\int_X (d\beta) \wedge \psi \neq 0$.
\end{enumerate}
Then the class $[\beta]_{n-1} \in E_{n-1}^{0,n-1}(X)$ (with leading $(0,n-1)$-component $\beta^{0,n-1}$) satisfies $d_{n-1}([\beta]_{n-1}) = [d\beta]_{n-1} \neq 0$ in $E_{n-1}^{n-1,1}(X)$.
\end{lemma}

\begin{proof}
Condition~(1) means $\beta \in F^0 A^{n-1}(X)$ with $d\beta \in F^{n-1} A^n(X)$, so $\beta \in Z_{n-1}^{0,n-1}$ represents a class $[\beta]_{n-1} \in E_{n-1}^{0,n-1}(X)$ with $d_{n-1}([\beta]_{n-1}) = [d\beta]_{n-1} \in E_{n-1}^{n-1,1}(X)$. Suppose for contradiction that $[d\beta]_{n-1} = 0$ in $E_{n-1}^{n-1,1}(X) = Z_{n-1}^{n-1,1} / \bigl(d(Z_{n-2}^{1,n-2}) + Z_{n-2}^{n,0}\bigr)$. Then there exist $\eta \in F^1 A^{n-1}(X)$ and $\gamma \in F^n A^n(X) = A^{n,0}(X)$ with $d\beta = d\eta + \gamma$. Wedging with $\psi \in F^1 A^n(X)$ and integrating over the closed manifold $X$ via Stokes' theorem gives
\[
\int_X (d\beta)\wedge\psi = \int_X (d\eta)\wedge\psi + \int_X \gamma\wedge\psi = \int_X d(\eta\wedge\psi) + (-1)^n \int_X \eta\wedge d\psi + \int_X \gamma\wedge\psi = 0,
\]
because $\gamma\wedge\psi \in F^n \wedge F^1 \subseteq F^{n+1} A^{2n}(X) = 0$ and $\eta\wedge d\psi \in F^1 \wedge F^n \subseteq F^{n+1} A^{2n}(X) = 0$. This contradicts~(3).
\end{proof}

When applied to left-invariant forms $\beta,\psi$ on a compact quotient $X = \Gamma \backslash G$, verifying (1)--(3) reduces strictly to finite exterior algebra on $\Lambda^\bullet\mathfrak{g}_{\CC}^*$, bypassing even Haar averaging and Nomizu's theorem.

\section{Refined Betti relations in every dimension (Theorem~\ref{thm:hahs} and Proposition~\ref{prop:u4-lift})}\label{sec:hahs}

\subsection{Proof of Theorem~\ref{thm:hahs}}

\textbf{Step 1: Definition of $N_{2m+2}$, integrability, and Malcev compactness.}
Fix $m \ge 1$ and set $n := 2m+2$. Define a real $2n$-dimensional Lie algebra $\mathfrak{g}_{2m+2}$ with a left-invariant almost complex structure $J$ by specifying its $(1,0)$-coframe
\[
\varphi^1,\; \varphi^2,\; \varphi^3,\; \sigma^1, \tau^1,\; \dots,\; \sigma^{m-1}, \tau^{m-1},\; \varphi^4
\]
(total $3 + 2(m-1) + 1 = 2m+2 = n$ generators, together with their conjugates) and exterior differential $d$ (extended by $d\bar\theta = \overline{d\theta}$):
\begin{equation}\label{eq:N-struct}
\begin{aligned}
d\varphi^1 &= d\varphi^2 = d\sigma^j = d\tau^j = 0 \qquad (1 \le j \le m-1), \\
d\varphi^3 &= \varphi^1 \wedge (\varphi^2 + \bar\varphi^2), \\
d\varphi^4 &= \varphi^1 \wedge \varphi^3 + i\,\varphi^1 \wedge \bar\varphi^1 + \Omega + R,
\end{aligned}
\end{equation}
where
\[
\Omega := \sum_{j=1}^{m-1} \sigma^j \wedge \tau^j \in \Lambda^{2,0}, \qquad
R := i\sum_{j=1}^{m-1} \sigma^j \wedge \bar\sigma^j \in \Lambda^{1,1}.
\]
(For $m = 1$, $n = 4$, the empty sums give $\Omega = R = 0$, leaving $d\varphi^1 = d\varphi^2 = 0$, $d\varphi^3 = \varphi^1 \wedge (\varphi^2 + \bar\varphi^2)$, and $d\varphi^4 = \varphi^1 \wedge \varphi^3 + i\,\varphi^1 \wedge \bar\varphi^1$.)

Clearly $d\Omega = dR = 0$, $d^2 = 0$ on $\varphi^1, \varphi^2, \sigma^j, \tau^j, \varphi^3$, and
\[
d^2\varphi^4 = -\varphi^1 \wedge d\varphi^3 = -\varphi^1 \wedge \varphi^1 \wedge (\varphi^2 + \bar\varphi^2) = 0,
\]
so $d^2 = 0$ on $\mathfrak{g}_{2m+2,\CC}^*$. Every $d\theta$ for $\theta \in \Lambda^{1,0}$ lies in $\Lambda^{2,0} \oplus \Lambda^{1,1}$ (zero $(0,2)$-component), so $J$ is integrable by Newlander--Nirenberg. The ascending $J$-invariant filtration $V_1 = \operatorname{span}\{\varphi^1, \varphi^2, \sigma^j, \tau^j, \text{conj.}\}$, $V_2 = V_1 \oplus \operatorname{span}\{\varphi^3, \bar\varphi^3\}$, $V_3 = V_2 \oplus \operatorname{span}\{\varphi^4, \bar\varphi^4\}$ satisfies $d(V_1) = 0$, $d(V_2) \subset \Lambda^2 V_1$, and $d(V_3) \subset \Lambda^2 V_2$, so $\mathfrak{g}_{2m+2}$ is a real $3$-step nilpotent Lie algebra. Writing each $(1,0)$-generator as $x + iy$ gives real structure constants in $\ZZ \subset \QQ$; by Malcev's theorem~\cite{Mal1951}, the simply connected nilpotent Lie group $G_{2m+2}$ admits a cocompact lattice $\Gamma$, yielding a compact complex $n$-fold nilmanifold $N_{2m+2} := \Gamma \backslash G_{2m+2}$.

\medskip
\noindent\textbf{Step 2: Exact telescoping coboundary $[\omega] = [-\bar\omega]$ in $H^{2m+1}(\mathfrak{g}_{2m+2};\CC)$.}
Set
\[
\omega := \varphi^1 \wedge \varphi^2 \wedge \varphi^3 \wedge \Omega^{m-1}
= (m-1)!\,\varphi^1 \wedge \varphi^2 \wedge \varphi^3 \wedge \sigma^1 \wedge \tau^1 \wedge \dots \wedge \sigma^{m-1} \wedge \tau^{m-1}
\in \Lambda^{2m+1,0}\mathfrak{g}_{2m+2,\CC}^*
\]
(with $\Omega^0 := 1$ when $m = 1$). Then $d\omega = \varphi^1 \wedge \varphi^2 \wedge (\varphi^1 \wedge (\varphi^2 + \bar\varphi^2)) \wedge \Omega^{m-1} = 0$ and $d\bar\omega = 0$.

Note four elementary identities: $\bar R = R$ (since $\overline{i\sigma^j\wedge\bar\sigma^j} = -i\bar\sigma^j\wedge\sigma^j = +i\sigma^j\wedge\bar\sigma^j$); $\Omega^m = \bar\Omega^m = 0$ (sum of $m-1$ simple $2$-forms); $\Omega^{m-1}\wedge R = \bar\Omega^{m-1}\wedge R = 0$ (as $\Omega^{m-1}$ contains every $\sigma^j$ and $\bar\Omega^{m-1}$ contains every $\bar\sigma^j$); and $d\bar\varphi^4 = \bar\varphi^1\wedge\bar\varphi^3 + i\,\varphi^1\wedge\bar\varphi^1 + \bar\Omega + R$. Define the explicit $2m$-form $\gamma_{2m+2} \in \Lambda^{2m}\mathfrak{g}_{2m+2,\CC}^*$ by
\begin{equation}\label{eq:gamma-telescope}
\begin{aligned}
\gamma_{2m+2} :=\;&\varphi^2 \wedge \Omega^{m-1} \wedge \varphi^4 + \bar\varphi^2 \wedge \bar\Omega^{m-1} \wedge \bar\varphi^4 \\
&+ i\sum_{k=0}^{m-2} (-1)^k \Bigl(\varphi^1 \wedge \varphi^2 \wedge \bar\varphi^1 \wedge \varphi^4 \wedge \Omega^{m-2-k} \wedge R^k + \varphi^1 \wedge \bar\varphi^2 \wedge \bar\varphi^1 \wedge \bar\varphi^4 \wedge \bar\Omega^{m-2-k} \wedge R^k\Bigr) \\
&+ (-1)^m i\,\varphi^1 \wedge \bar\varphi^3 \wedge R^{m-1}.
\end{aligned}
\end{equation}
Differentiating each piece (noting $\Omega, \bar\Omega, R$ are $d$-closed of even degree~$2$, while $\varphi^2\wedge\Omega^{m-1}$ and $\varphi^1\wedge\varphi^2\wedge\bar\varphi^1$ have odd degree):
\begin{enumerate}
\item Using $\Omega^m = \Omega^{m-1}\wedge R = 0$,
\[
d(\varphi^2 \wedge \Omega^{m-1} \wedge \varphi^4) = -\varphi^2 \wedge \Omega^{m-1} \wedge (\varphi^1\wedge\varphi^3 + i\,\varphi^1\wedge\bar\varphi^1) = \omega + i\,\varphi^1\wedge\varphi^2\wedge\bar\varphi^1\wedge\Omega^{m-1}.
\]
\item Using $\bar\Omega^m = \bar\Omega^{m-1}\wedge R = 0$ and $-\bar\varphi^2\wedge i\varphi^1\wedge\bar\varphi^1 = +i\varphi^1\wedge\bar\varphi^2\wedge\bar\varphi^1$,
\[
d(\bar\varphi^2 \wedge \bar\Omega^{m-1} \wedge \bar\varphi^4) = -\bar\varphi^2 \wedge \bar\Omega^{m-1} \wedge (\bar\varphi^1\wedge\bar\varphi^3 + i\,\varphi^1\wedge\bar\varphi^1) = \bar\omega + i\,\varphi^1\wedge\bar\varphi^2\wedge\bar\varphi^1\wedge\bar\Omega^{m-1}.
\]
\item Since $\varphi^1\wedge\bar\varphi^1\wedge d\varphi^4 = \varphi^1\wedge\bar\varphi^1\wedge(\Omega + R)$, the first telescoping sum differentiates to
\[
-i\,\varphi^1\wedge\varphi^2\wedge\bar\varphi^1 \wedge \sum_{k=0}^{m-2}(-1)^k\bigl(\Omega^{m-1-k}R^k + \Omega^{m-2-k}R^{k+1}\bigr) = -i\,\varphi^1\wedge\varphi^2\wedge\bar\varphi^1 \wedge \bigl(\Omega^{m-1} + (-1)^{m-2}R^{m-1}\bigr).
\]
Adding to Item~1 cancels $\Omega^{m-1}$ and leaves $\omega + (-1)^{m-1}i\,\varphi^1\wedge\varphi^2\wedge\bar\varphi^1\wedge R^{m-1}$ (which holds identically at $m=1$, where the sum is empty).
\item Identically, the second telescoping sum cancels $\bar\Omega^{m-1}$ from Item~2 and leaves $\bar\omega + (-1)^{m-1}i\,\varphi^1\wedge\bar\varphi^2\wedge\bar\varphi^1\wedge R^{m-1}$.
\item Finally, using $d\bar\varphi^3 = \bar\varphi^1\wedge(\bar\varphi^2 + \varphi^2)$ and $\varphi^1\wedge\bar\varphi^1\wedge\theta = -\varphi^1\wedge\theta\wedge\bar\varphi^1$,
\[
d\bigl((-1)^m i\,\varphi^1\wedge\bar\varphi^3\wedge R^{m-1}\bigr) = (-1)^m i\,\bigl(\varphi^1\wedge\varphi^2\wedge\bar\varphi^1 + \varphi^1\wedge\bar\varphi^2\wedge\bar\varphi^1\bigr)\wedge R^{m-1}.
\]
\end{enumerate}
Summing Items~1--5 cancels the $(-1)^{m-1}$ and $(-1)^m$ terms identically (Figure~\ref{fig:zigzag-N}), giving
\[
d(\gamma_{2m+2}) = \omega + \bar\omega \qquad \Longrightarrow \qquad [\omega] = [-\bar\omega] \in H^{2m+1}(\mathfrak{g}_{2m+2};\CC).
\]

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
  \draw[->, black!70, thick] (0,0) -- (6.3,0) node[right, font=\footnotesize] {$p$};
  \draw[->, black!70, thick] (0,0) -- (0,4.85) node[above, font=\footnotesize] {$q$};
  \foreach \x/\lab in {0.8/0, 1.85/1, 3.15/{$\cdots$}, 4.45/{$2m$}, 5.55/{$2m{+}1$}} {
    \draw (\x,0) -- (\x,-0.08) node[below, font=\scriptsize] {\lab};
  }
  \foreach \y/\lab in {0.70/0, 1.45/1, 2.30/{$\cdots$}, 3.45/{$2m$}, 4.25/{$2m{+}1$}} {
    \draw (0,\y) -- (-0.08,\y) node[left, font=\scriptsize] {\lab};
  }

  \fill[ProvedGreen] (5.55, 0.70) circle (3.2pt);
  \node[font=\scriptsize\bfseries, text=ProvedGreen, anchor=south] at (5.68, 0.92) {$\omega \in \Lambda^{2m+1,0}$};

  \fill[ProvedGreen] (0.80, 4.25) circle (3.2pt);
  \node[font=\scriptsize\bfseries, text=ProvedGreen, anchor=south west] at (0.90, 4.24) {$-\bar\omega \in \Lambda^{0,2m+1}$};

  \fill[CurveBlue] (4.45, 0.70) circle (2.6pt);
  \node[font=\scriptsize, text=CurveBlue, anchor=north] at (4.45, 0.57) {$\gamma^{2m,0}$};
  \fill[CurveBlue] (3.45, 1.45) circle (2.6pt);
  \node[font=\scriptsize, text=CurveBlue, anchor=north east] at (3.40, 1.40) {$\gamma^{2m-1,1}$};
  \fill[AccentGold] (2.65, 2.15) circle (2.6pt);
  \node[font=\scriptsize, text=AccentGold, anchor=south west] at (2.72, 2.16) {$\gamma^{m,m}$ (cap)};
  \fill[CurveBlue] (1.85, 2.85) circle (2.6pt);
  \node[font=\scriptsize, text=CurveBlue, anchor=north east] at (1.78, 2.78) {$\gamma^{1,2m-1}$};
  \fill[CurveBlue] (0.80, 3.45) circle (2.6pt);
  \node[font=\scriptsize, text=CurveBlue, anchor=north west] at (0.86, 3.38) {$\gamma^{0,2m}$};

  \draw[CurveBlue, fill=white, thick] (4.45, 1.45) circle (2.1pt);
  \draw[CurveBlue, fill=white, thick] (1.85, 3.45) circle (2.1pt);

  \draw[->, ProvedGreen, thick] (4.56, 0.70) -- (5.43, 0.70) node[midway, below, font=\scriptsize] {$\partial$};
  \draw[->, CurveBlue, thick] (4.45, 0.80) -- (4.45, 1.36) node[midway, left, font=\fontsize{6.2}{7.0}\selectfont] {$\bar\partial$};
  \draw[->, CurveBlue, thick] (3.55, 1.45) -- (4.36, 1.45) node[midway, above, font=\fontsize{6.2}{7.0}\selectfont] {$\partial$};
  \draw[CurveBlue, dashed, thick] (3.37, 1.52) -- (2.73, 2.08);
  \draw[CurveBlue, dashed, thick] (2.57, 2.22) -- (1.93, 2.78);
  \draw[->, CurveBlue, thick] (1.85, 2.95) -- (1.85, 3.36) node[midway, right, font=\fontsize{6.2}{7.0}\selectfont] {$\bar\partial$};
  \draw[->, CurveBlue, thick] (0.90, 3.45) -- (1.76, 3.45) node[midway, above, font=\fontsize{6.2}{7.0}\selectfont] {$\partial$};
  \draw[->, ProvedGreen, thick] (0.80, 3.56) -- (0.80, 4.14) node[midway, left, font=\scriptsize] {$\bar\partial$};

  \node[font=\footnotesize, align=left, anchor=west] at (7.15, 3.90) {\textbf{Telescoping bridge on $N_{2m+2}$:}};
  \node[font=\scriptsize, align=left, anchor=west] at (7.15, 3.05) {1. Endpoints $\varphi^2\Omega^{m-1}\varphi^4$ and $\bar\varphi^2\bar\Omega^{m-1}\bar\varphi^4$\\
    \quad produce $\omega$ and $\bar\omega$ plus $\Omega^{m-1}$ / $\bar\Omega^{m-1}$ tails.};
  \node[font=\scriptsize, align=left, anchor=west] at (7.15, 2.05) {2. Alternating sum ($k = 0,\dots,m-2$) cancels\\
    \quad $\Omega^{m-1-k}R^k \leftrightarrow \Omega^{m-2-k}R^{k+1}$ at open corners.};
  \node[font=\scriptsize, align=left, anchor=west] at (7.15, 1.05) {3. Central cap $(-1)^m i\,\varphi^1\bar\varphi^3 R^{m-1}$ cancels\\
    \quad both residual $R^{m-1}$ tails: $d\gamma_{2m+2} = \omega + \bar\omega$.};
\end{tikzpicture}
\caption{Bidegree structure of the odd zigzag $S_{2m+1}^{2m+1,2m+1}$ on $N_{2m+2}$ ($n = 2m+2 \ge 4$): the explicit $2m$-form $\gamma_{2m+2}$ in~\eqref{eq:gamma-telescope} telescopes across the $(p+q = 2m)$-antidiagonal (with pairwise $\partial/\bar\partial$ cancellation at the open $(p+q = 2m+1)$ corners) to identify the nonzero holomorphic class $[\omega] \in V^{2m+1,0}$ with the antiholomorphic class $[-\bar\omega] \in V^{0,2m+1}$.}
\label{fig:zigzag-N}
\end{figure}

\medskip
\noindent\textbf{Step 3: Non-triviality ($[\omega] \neq 0$ in $H^{2m+1}(\mathfrak{g}_{2m+2};\CC)$).}
Set $u := \varphi^2 + \bar\varphi^2$ and $v := i(\varphi^2 - \bar\varphi^2)$, so $\varphi^2 = \frac{1}{2}(u - iv)$, $\bar\varphi^2 = \frac{1}{2}(u + iv)$, and $du = dv = 0$. Because $v$ appears in $d\theta$ for no generator $\theta$, the dual basis vector $V \in \mathfrak{g}_{2m+2}$ (annihilating $u$ and all other generators) is central, whence $\mathcal{L}_V = d\iota_V + \iota_V d = 0$, i.e., $\iota_V \circ d = -d \circ \iota_V$.

Since $du = dv = 0$, the ideal $(u,v)$ is a differential ideal, giving a DGA surjection $\pi : \Lambda^\bullet\mathfrak{g}_{2m+2,\CC}^* \twoheadrightarrow \Lambda^\bullet\mathfrak{q}_{4m+2,\CC}^*$ onto the real $(4m+2)$-dimensional $2$-step quotient algebra generated by $\varphi^1, \varphi^3, \sigma^j, \tau^j, \varphi^4$ and conjugates, with $d\varphi^1 = d\varphi^3 = d\sigma^j = d\tau^j = 0$ and $d\varphi^4 = \varphi^1\wedge\varphi^3 + i\,\varphi^1\wedge\bar\varphi^1 + \Omega + R$. Define an algebra homomorphism $\Phi : \Lambda^\bullet\mathfrak{q}_{4m+2,\CC}^* \to \Lambda^\bullet(\varphi^1, \bar\varphi^1, \sigma^1, \bar\sigma^1, \dots, \sigma^{m-1}, \bar\sigma^{m-1})$ (endowed with zero differential) by
\[
\Phi(\varphi^1) = \varphi^1, \quad \Phi(\bar\varphi^1) = \bar\varphi^1, \quad \Phi(\sigma^j) = \sigma^j, \quad \Phi(\bar\sigma^j) = \bar\sigma^j,
\]
\[
\Phi(\varphi^3) = -i\,\bar\varphi^1, \quad \Phi(\bar\varphi^3) = +i\,\varphi^1, \quad \Phi(\tau^j) = -i\,\bar\sigma^j, \quad \Phi(\bar\tau^j) = +i\,\sigma^j, \quad \Phi(\varphi^4) = \Phi(\bar\varphi^4) = 0.
\]
Direct evaluation gives $\Phi(d\varphi^4) = \Phi(d\bar\varphi^4) = (-i+i)\varphi^1\wedge\bar\varphi^1 + \sum_{j=1}^{m-1}(-i+i)\sigma^j\wedge\bar\sigma^j = 0$, so $\Phi \circ d = 0$. If $\omega = d\beta$ in $\Lambda^\bullet\mathfrak{g}_{2m+2,\CC}^*$, then $\Phi(\pi(\iota_V(d\beta))) = -\Phi(d(\pi(\iota_V\beta))) = 0$. Yet $\iota_V(\varphi^2) = -\frac{i}{2}$, so $\pi(\iota_V(\omega)) = \frac{i}{2}\varphi^1\wedge\varphi^3\wedge\Omega^{m-1}$ and
\[
\Phi(\pi(\iota_V(\omega))) = \frac{i}{2}(-i)^m(m-1)!\,\varphi^1\wedge\bar\varphi^1\wedge\sigma^1\wedge\bar\sigma^1\wedge\dots\wedge\sigma^{m-1}\wedge\bar\sigma^{m-1} \neq 0,
\]
a contradiction. Thus $[\omega] \neq 0 \in H^{2m+1}(\mathfrak{g}_{2m+2};\CC)$.

\medskip
\noindent\textbf{Step 4: Exact uniqueness ($b_{2m+1}^{2m+1,2m+1}(\mathfrak{g}_{2m+2}) = 1$).}
A basis of $\Lambda^{2m+1,0}\mathfrak{g}_{2m+2,\CC}^*$ consists of the $2m+2$ monomials omitting one generator from $\{\varphi^1, \varphi^2, \varphi^3, \sigma^1, \tau^1, \dots, \sigma^{m-1}, \tau^{m-1}, \varphi^4\}$. Direct inspection shows $\ker(d|_{\Lambda^{2m+1,0}})$ has dimension $m+2$, spanned by $\omega$ (omitting $\varphi^4$), $\xi_3 := \varphi^1\wedge\varphi^2\wedge\Omega^{m-1}\wedge\varphi^4$ (omitting $\varphi^3$), $\xi_2 := \varphi^1\wedge\varphi^3\wedge\Omega^{m-1}\wedge\varphi^4$ (omitting $\varphi^2$), and $\xi_{\tau^j} := \varphi^1\wedge\varphi^2\wedge\varphi^3\wedge\sigma^j\wedge\Omega_{\neq j}^{m-2}\wedge\varphi^4$ (omitting $\tau^j$, $1 \le j \le m-1$, where $\Omega_{\neq j} := \sum_{k \neq j}\sigma^k\wedge\tau^k$), since the monomial omitting $\varphi^1$ has a unique $\varphi^1\wedge\varphi^2\wedge\bar\varphi^2\wedge\dots\wedge\varphi^4$ term in its differential, and each monomial omitting $\sigma^j$ has a unique $i\sigma^j\wedge\bar\sigma^j\wedge\dots$ term.

Suppose $\xi = c_0\omega + \varphi^4\wedge\xi_0 \in \ker(d|_{\Lambda^{2m+1,0}})$, where $\xi_0 = c_3\varphi^1\wedge\varphi^2\wedge\Omega^{m-1} + c_2\varphi^1\wedge\varphi^3\wedge\Omega^{m-1} + \sum_{j=1}^{m-1} d_j\varphi^1\wedge\varphi^2\wedge\varphi^3\wedge\sigma^j\wedge\Omega_{\neq j}^{m-2}$ lies in the lower subalgebra $\Lambda^\bullet_{\low}$ (generated by all variables except $\varphi^4, \bar\varphi^4$), satisfies $\xi + \bar\zeta = d\gamma$ for some $\bar\zeta \in \ker(d|_{\Lambda^{0,2m+1}})$ and $\gamma \in \Lambda^{2m}\mathfrak{g}_{2m+2,\CC}^*$. Write
\[
\gamma = \gamma_0 + \varphi^4\wedge\gamma_1 + \bar\varphi^4\wedge\gamma_2 + \varphi^4\wedge\bar\varphi^4\wedge\gamma_3 \qquad (\gamma_0, \gamma_1, \gamma_2, \gamma_3 \in \Lambda^\bullet_{\low}).
\]
Extracting the $\varphi^4$-coefficient of $d\gamma = \xi + \bar\zeta$ yields $\xi_0 = -d_{\low}(\gamma_1) - (d\bar\varphi^4)\wedge\gamma_3$ in $\Lambda^{2m}_{\low}$.
\begin{enumerate}
\item \emph{Bidegree $(2m,0)$:} Since $d\bar\varphi^4 \in \Lambda^{0,2}_{\low} \oplus \Lambda^{1,1}_{\low}$ has zero $(2,0)$-part, $\xi_0 = -\partial_{\low}(\gamma_1^{2m-1,0})$. The unique nonzero $\partial_{\low}$ on $(1,0)$-generators of $\Lambda^\bullet_{\low}$ is $\partial_{\low}\varphi^3 = \varphi^1\wedge\varphi^2$, so $\im(\partial_{\low} : \Lambda^{2m-1,0}_{\low} \to \Lambda^{2m,0}_{\low}) = \CC\cdot(\varphi^1\wedge\varphi^2\wedge\Omega^{m-1})$, arising uniquely from $\varphi^3\wedge\Omega^{m-1}$. Hence $c_2 = d_1 = \dots = d_{m-1} = 0$, leaving $\xi_0 = c_3\varphi^1\wedge\varphi^2\wedge\Omega^{m-1}$ and fixing the coefficient of $\varphi^3\wedge\Omega^{m-1}$ in $\gamma_1^{2m-1,0}$ to $-c_3$.
\item \emph{Bidegree $(2m-1,1)$, coefficient of $\varphi^1\wedge\bar\varphi^2\wedge\Omega^{m-1}$:} In $0 = \bar\partial_{\low}(\gamma_1^{2m-1,0}) + \partial_{\low}(\gamma_1^{2m-2,1}) + (d\bar\varphi^4)^{1,1}\wedge\gamma_3^{2m-2,0}$, the first term contributes $-c_3$ (as $\bar\partial_{\low}\varphi^3 = \varphi^1\wedge\bar\varphi^2$ is the unique nonzero $\bar\partial_{\low}$ on $(1,0)$-generators), every term of $\partial_{\low}(\gamma_1^{2m-2,1})$ is divisible by $\varphi^2$ (since $\partial_{\low}\varphi^3 = \varphi^{12}$ and $\partial_{\low}\bar\varphi^3 = -\varphi^2\wedge\bar\varphi^1$ are the only nonzero $\partial_{\low}$-differentials on generators of $\Lambda^\bullet_{\low}$, hence contributing~$0$), and $(d\bar\varphi^4)^{1,1} = i\varphi^1\wedge\bar\varphi^1 + i\sum_j\sigma^j\wedge\bar\sigma^j$ omits $\bar\varphi^2$ (hence contributes~$0$). Thus $-c_3 = 0 \implies c_3 = 0$.
\end{enumerate}
Hence $\xi = c_0\omega$, proving $V^{2m+1,0}_{\inv} \cap V^{0,2m+1}_{\inv} = \CC\cdot[\omega]$ and $b_{2m+1}^{2m+1,2m+1}(\mathfrak{g}_{2m+2}) = 1$.

\medskip
\noindent\textbf{Step 5: Lift to smooth cohomology of $N_{2m+2}$.}
By Nomizu's theorem~\cite{Nom1954}, $\iota_* : H^*(\mathfrak{g}_{2m+2};\CC) \xrightarrow{\sim} H^*_{\dR}(N_{2m+2};\CC)$ is an isomorphism. By Lemma~\ref{lem:haar}, the Haar-averaging projection $P_0 : A^{\bullet,\bullet}(N_{2m+2}) \to \Lambda^{\bullet,\bullet}\mathfrak{g}_{2m+2,\CC}^*$ preserves bidegrees, commutes with $\partial_J, \bar\partial_J, d$, and satisfies $(P_0)_* = \iota_*^{-1}$ on $H^*_{\dR}$. If a smooth de Rham class $c \in H^{2m+1}_{\dR}(N_{2m+2};\CC)$ is represented by both a $d$-closed $(2m+1,0)$-form $\tilde\omega$ and a $d$-closed $(0,2m+1)$-form $\tilde\eta$, then $P_0(\tilde\omega) \in \ker(d|_{\Lambda^{2m+1,0}})$ and $P_0(\tilde\eta) \in \ker(d|_{\Lambda^{0,2m+1}})$ represent the same class $\iota_*^{-1}(c)$. Hence $\iota_*$ identifies $V^{2m+1,0}_{\inv} \cap V^{0,2m+1}_{\inv}$ with $V^{2m+1,0}(N_{2m+2}) \cap V^{0,2m+1}(N_{2m+2})$, giving $b_{2m+1}^{2m+1,2m+1}(N_{2m+2}) = 1$ by~\eqref{eq:b-corner}. \hfill$\square$

\subsection{Proof of Proposition~\ref{prop:u4-lift} (integral lift \texorpdfstring{$\Sym_{S_3^{3,3}}(4) \in \UU_4$}{Sym S3 in U4})}

Let $K_4$ be the compact $2$-step integer nilmanifold of complex dimension~$4$ defined by
\[
d\varphi^1 = d\varphi^2 = 0, \qquad d\varphi^3 = \varphi^{1\bar 2}, \qquad d\varphi^4 = \varphi^{12} + \varphi^{2\bar 2}.
\]
Both $N_4$ ($m=1$ in Theorem~\ref{thm:hahs}) and $K_4$ carry rational nilpotent complex structures ($J(\mathfrak{g}_{\QQ}) = \mathfrak{g}_{\QQ}$) realized as iterated principal holomorphic central torus bundles, so $\Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^* \hookrightarrow A^{\bullet,\bullet}$ is an $E_1$-isomorphism by Console--Fino~\cite{CF2001} and Rollenske~\cite{Rol2009}. By exact finite-dimensional rank computations on their $256$-dimensional exterior algebras (recorded in Appendix~\ref{app:prop15}), both manifolds degenerate at $E_2 = E_\infty$, satisfy $b_3^{3,3}(N_4) = 1$ and $b_3^{3,3}(K_4) = 0$ (the latter also following conceptually from Theorem~\ref{thm:obstructions}(2B)), and have even-zigzag parts
\begin{align*}
[N_4]^{\mathrm{even}} &= 2\,\Sym_{S_{1,1}^{1,1}}(4) + 2\,\Sym_{S_{1,1}^{1,2}}(4) + 2\,\Sym_{S_{1,1}^{1,3}}(4), \\
[K_4]^{\mathrm{even}} &= \Sym_{S_{1,1}^{0,1}}(4) + \Sym_{S_{1,1}^{1,1}}(4) + 2\,\Sym_{S_{1,1}^{1,2}}(4) + 2\,\Sym_{S_{1,1}^{1,3}}(4).
\end{align*}
Because $[\CP^1] = S_0^{0,0} + S_2^{1,1}$ shifts bidegrees by $(0,0)$ and $(1,1)$, multiplying the known integral classes $\Sym_{S_{1,1}^{1,1}}(3), \Sym_{S_{1,1}^{0,1}}(3) \in \UU_3$~\cite[\S9.1]{Ste2022} by $[\CP^1]$ gives $\Sym_{S_{1,1}^{1,1}}(3)\cdot[\CP^1] = \Sym_{S_{1,1}^{1,1}}(4) + \Sym_{S_{1,1}^{1,2}}(4)$ and $\Sym_{S_{1,1}^{0,1}}(3)\cdot[\CP^1] = \Sym_{S_{1,1}^{0,1}}(4) + \Sym_{S_{1,1}^{1,2}}(4)$, so the $\Sym_{S_{1,1}^{1,2}}(4)$ terms cancel to yield
\[
\bigl(\Sym_{S_{1,1}^{1,1}}(3) - \Sym_{S_{1,1}^{0,1}}(3)\bigr)\cdot[\CP^1] = \Sym_{S_{1,1}^{1,1}}(4) - \Sym_{S_{1,1}^{0,1}}(4) = [N_4]^{\mathrm{even}} - [K_4]^{\mathrm{even}}.
\]
Let $\RB_4^{\mathrm{old}} \subset \RB_4^{\form}$ denote the subgroup spanned by all degree-$4$ odd zigzags except $\Sym_{S_3^{3,3}}(4)$, and $s : \RB_*^{\form} \hookrightarrow \UU_*^{\form}$ Stelzig's canonical odd-zigzag section. Subtracting cancels all even zigzags identically:
\[
[N_4] - [K_4] - \bigl(\Sym_{S_{1,1}^{1,1}}(3) - \Sym_{S_{1,1}^{0,1}}(3)\bigr)\cdot[\CP^1] \equiv \Sym_{S_3^{3,3}}(4) \pmod{s(\RB_4^{\mathrm{old}})}.
\]
Every generator of $\RB_4^{\mathrm{old}}$ lifts integrally into $\UU_4$: degree-$\le 3$ odd zigzags lift integrally into $\UU_{\le 3}$ and generate all lower-degree products in $\UU_4$, while the remaining primitive degree-$4$ generator $L_4$ lifts directly via the $E_1$-degenerate Oeljeklaus--Toma $4$-fold~\cite[Remarks~8.12, 9.5 and Corollary~9.6]{Ste2022}. Thus $s(\RB_4^{\mathrm{old}}) \subset \UU_4$, yielding $\Sym_{S_3^{3,3}}(4) \in \UU_4$ over $\ZZ$. \hfill$\square$

\section{Universal ring and Chern--HRR in complex dimension three (Theorem~\ref{thm:dim3})}\label{sec:dim3}

Let $G := \CC_z \ltimes \CC^2_{u,w}$ have group law
\[
(z_1, u_1, w_1)\cdot(z_2, u_2, w_2) = \bigl(z_1 + z_2,\; u_1 + e^{z_1}u_2,\; w_1 + e^{-\bar z_1}w_2\bigr).
\]
Diagonalize $A = \begin{psmallmatrix}2 & 1 \\ 1 & 1\end{psmallmatrix} \in \SL(2,\ZZ)$ via $P^{-1} A P = \diag(\lambda, \lambda^{-1})$ ($\lambda = \frac{3+\sqrt{5}}{2} = e^{t_0}$), set $\Lambda_0 := P^{-1}(\ZZ^2) \subset \RR^2$, $\Lambda := \Lambda_0 + i\Lambda_0 \subset \CC^2$, and $\Gamma := (t_0\ZZ + 2\pi i\ZZ) \ltimes \Lambda \subset G$. For $z_1 = p t_0 + 2\pi i q$ ($p,q \in \ZZ$), $e^{z_1} = \lambda^p$ and $e^{-\bar z_1} = \lambda^{-p}$ act on $\Lambda$ by $P^{-1} A^p P$, so $\Gamma$ is a cocompact lattice and $G$ is unimodular ($e^{2\operatorname{Re}z}\cdot e^{-2\operatorname{Re}z} = 1$). Equip the compact $3$-fold $X_3 := \Gamma \backslash G$ with the global left-invariant $(1,0)$-coframe
\begin{equation}\label{eq:X3-coframe}
\varphi^1 := e^{-z} du + \tfrac{1}{2} e^z d\bar w, \qquad \varphi^2 := dz, \qquad \varphi^3 := e^{\bar z} dw.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:dim3}]
\textbf{Step 1: Structure equations, integrability, and trivial tangent bundle.}
Direct differentiation of~\eqref{eq:X3-coframe} gives
\begin{equation}\label{eq:X3-diff}
\begin{aligned}
\partial_J \varphi^1 &= \varphi^{12}, & \bar\partial_J \varphi^1 &= \varphi^{2\bar 3}, & \partial_J \varphi^2 &= 0, & \bar\partial_J \varphi^2 &= 0, & \partial_J \varphi^3 &= 0, & \bar\partial_J \varphi^3 &= \bar\varphi^2\wedge\varphi^3, \\
\partial_J \bar\varphi^1 &= \bar\varphi^2\wedge\varphi^3, & \bar\partial_J \bar\varphi^1 &= \bar\varphi^{12}, & \partial_J \bar\varphi^2 &= 0, & \bar\partial_J \bar\varphi^2 &= 0, & \partial_J \bar\varphi^3 &= \varphi^{2\bar 3}, & \bar\partial_J \bar\varphi^3 &= 0.
\end{aligned}
\end{equation}
Thus $d(\Lambda^{1,0}) \subseteq \Lambda^{2,0} \oplus \Lambda^{1,1}$ and $J$ is integrable. The dual global $(1,0)$-frame is $Z_1 = e^z\partial_u$, $Z_2 = \partial_z$, $Z_3 = e^{-\bar z}\partial_w - \frac{1}{2}e^{\bar z}\partial_{\bar u}$ (with conjugates $\bar Z_1 = e^{\bar z}\partial_{\bar u}$, $\bar Z_2 = \partial_{\bar z}$, $\bar Z_3 = e^{-z}\partial_{\bar w} - \frac{1}{2}e^z\partial_u$), trivializing $T^{1,0}X_3$ globally and forcing all rational Chern classes and Chern numbers of $X_3$ to vanish ($c_i(X_3) = 0 \in H^{2i}(X_3;\QQ)$, $[X_3] = 0 \in \Omega_3^U$).

\medskip
\noindent\textbf{Step 2: Diophantine $\bar\partial_J$-contraction homotopy on nonzero fiber modes.}
(For general solvmanifold Dolbeault computations, see also Kasuya--Stelzig~\cite[\S4.3 and Appendix~A]{KS2023}; we give a self-contained smooth contraction below.) Let $\Pi_{\fib} : A^{\bullet,\bullet}(X_3) \to A^{\bullet,\bullet}(X_3)$ be the $T^4$-fiber averaging projection $(\Pi_{\fib}f)(z) := \vol(T^4)^{-1}\int_{\CC^2/\Lambda} f(z,u,w)\,d\mu(u,w)$ applied componentwise in the global frame $\{\varphi^I\wedge\bar\varphi^K\}$. Because $\Pi_{\fib}$ commutes with $\partial_J$ and $\bar\partial_J$, $A^{\bullet,\bullet}(X_3) = \im(\Pi_{\fib}) \oplus \ker(\Pi_{\fib})$ as double complexes.

Let $\Lambda^* := \{\xi = (\xi_1, \xi_2) \in \CC^2 : \operatorname{Re}(\xi_1\bar u + \xi_2\bar w) \in \ZZ\;\forall(u,w)\in\Lambda\} = \Lambda_0^* + i\Lambda_0^*$, where $\Lambda_0^* = P^T(\ZZ^2)$. Since $A^T = A \in \SL(2,\ZZ)$, $D(\xi_1,\xi_2) := (\lambda\xi_1, \lambda^{-1}\xi_2)$ preserves $\Lambda^*$. The eigenvectors of $A$ are proportional to $(1, \frac{\sqrt{5}-1}{2})$ and $(1, -\frac{\sqrt{5}+1}{2})$, so for any $\eta = P^T(k_1,k_2) \in \Lambda_0^*\setminus\{0\}$ we have $\eta_1 = c_A(k_1 + k_2\frac{\sqrt{5}-1}{2})$ ($c_A \in \RR^\times$). Because $(k_1 + k_2\frac{\sqrt{5}-1}{2})(k_1 - k_2\frac{\sqrt{5}+1}{2}) = k_1^2 - k_1k_2 - k_2^2 \in \ZZ\setminus\{0\}$ has magnitude $\ge 1$,
\[
|\eta_1| \ge \frac{|c_A|}{|k_1| + 2|k_2|} \ge \frac{c_1}{1 + |\eta|} \qquad \forall \eta \in \Lambda_0^*\setminus\{0\}.
\]
Hence for every $\xi = \eta + i\zeta \in \Lambda^*\setminus\{0\}$, $|\xi_1| \ge \max(|\eta_1|, |\zeta_1|) \ge c_1/(1 + |\xi|) > 0$, so $|\xi_1|^{-1} \le c_1^{-1}(1 + |\xi|)$.

Expand any smooth $\omega \in \ker(\Pi_{\fib})$ in fiber Fourier modes $\omega(z,u,w) = \sum_{\xi \in \Lambda^*\setminus\{0\}} \omega_\xi(z)\chi_\xi(u,w)$ with $\chi_\xi(u,w) := \exp(2\pi i\operatorname{Re}(\xi_1\bar u + \xi_2\bar w))$, where $\omega_\xi(z+2\pi i) = \omega_\xi(z)$, $\omega_\xi(z+t_0) = \omega_{D\xi}(z)$, and all $z$-derivatives decay faster than any power of $(1 + |\xi|)^{-1}$ uniformly on $x \in [0,t_0]$. On mode $\xi$, $\bar Z_1(\chi_\xi) = \mu_1(\xi,z)\chi_\xi$ with $\mu_1(\xi,z) := \pi i\xi_1 e^{\bar z} \neq 0$. By~\eqref{eq:X3-diff}, $\bar\partial_J(\bar\varphi^1) = -\bar\varphi^2\wedge\bar\varphi^1$ while $\bar\partial_J$ of all other five frame generators omits $\bar\varphi^1$. Writing $\omega_\xi = \bar\varphi^1\wedge\alpha_\xi + \beta_\xi$ ($\alpha_\xi,\beta_\xi$ free of $\bar\varphi^1$) gives
\[
(\bar\partial_J\omega)_\xi = \bar\varphi^1\wedge\bigl(\bar\varphi^2\wedge\alpha_\xi - \bar\partial'_J\alpha_\xi + \mu_1(\xi,z)\beta_\xi\bigr) + \bar\partial'_J\beta_\xi,
\]
where $\bar\partial'_J$ is the $\bar\varphi^1$-free part of $\bar\partial_J$. Define
\[
(H\omega)_\xi(z) := \frac{1}{\mu_1(\xi,z)}\,\alpha_\xi(z) = \frac{e^{-\bar z}}{\pi i\xi_1}\,\alpha_\xi(z).
\]
Then $(H\omega)_\xi(z+2\pi i) = (H\omega)_\xi(z)$ and $(H\omega)_\xi(z+t_0) = (H\omega)_{D\xi}(z)$; on $x \in [0,t_0]$, $|e^{-\bar z}| \in [\lambda^{-1},1]$ and $|\xi_1|^{-1} \le c_1^{-1}(1 + |\xi|)$ grows only linearly, preserving rapid decay of all derivatives so $H\omega \in \ker(\Pi_{\fib})^{p,q-1}$ is globally smooth. Using $\partial_{\bar z}(\mu_1^{-1}) = -\mu_1^{-1}$,
\[
(\bar\partial_J H\omega)_\xi = \bar\varphi^1\wedge\alpha_\xi + \mu_1^{-1}(-\bar\varphi^2\wedge\alpha_\xi + \bar\partial'_J\alpha_\xi), \qquad
(H\bar\partial_J\omega)_\xi = \mu_1^{-1}(\bar\varphi^2\wedge\alpha_\xi - \bar\partial'_J\alpha_\xi) + \beta_\xi,
\]
whence $(\bar\partial_J H + H\bar\partial_J)\omega = \omega$ on $\ker(\Pi_{\fib})$. Thus $\im(\Pi_{\fib}) \hookrightarrow A^{\bullet,\bullet}(X_3)$ is an $E_1$-isomorphism.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
  \begin{scope}[shift={(0,0)}]
    \node[font=\footnotesize\bfseries] at (3.0, 4.45) {(a) $E_1^{p,q}(X_3)$ dimensions (total $48$) \& $d_2$-arrows};
    \foreach \p in {0,1,2,3} {
      \foreach \q in {0,1,2,3} {
        \draw[black!22] (\p*1.5, \q*1.05) rectangle (\p*1.5+1.4, \q*1.05+0.95);
      }
      \node[font=\scriptsize, text=black!75] at (\p*1.5+0.7, -0.25) {$p=\p$};
    }
    \foreach \q in {0,1,2,3} {
      \node[font=\scriptsize, text=black!75, anchor=east] at (-0.1, \q*1.05+0.47) {$q=\q$};
    }

    \draw[->, ProvedGreen, line width=1.6pt] (0.65, 1.28) -- (3.85, 0.22)
      node[pos=0.68, below, sloped, font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=ProvedGreen, inner sep=1pt] {$d_2^{0,1}$ (NEW)};
    \draw[->, CurveBlue, line width=1.3pt] (0.65, 2.33) -- (3.85, 1.27)
      node[pos=0.58, below, sloped, font=\fontsize{6.2}{7.0}\selectfont, text=CurveBlue, inner sep=1pt] {$d_2^{0,2}$};
    \draw[->, CurveBlue!85!black, line width=1.25pt, dashed] (2.15, 2.33) -- (5.35, 1.27)
      node[pos=0.58, below, sloped, font=\fontsize{6.2}{7.0}\selectfont, text=CurveBlue!85!black, inner sep=1pt] {$d_2^{1,2}$};
    \draw[->, ProvedGreen!80!black, line width=1.25pt, dashed] (2.15, 3.38) -- (5.35, 2.32)
      node[pos=0.58, below, sloped, font=\fontsize{6.2}{7.0}\selectfont, text=ProvedGreen!80!black, inner sep=1pt] {$d_2^{1,3}$};

    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (0.04, 0.92) {$1$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (1.54, 0.92) {$2$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (3.04, 0.92) {$2$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (4.54, 0.92) {$1$};

    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (0.04, 1.97) {$3$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (1.54, 1.97) {$6$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (3.04, 1.97) {$6$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (4.54, 1.97) {$3$};

    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (0.04, 3.02) {$3$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (1.54, 3.02) {$6$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (3.04, 3.02) {$6$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (4.54, 3.02) {$3$};

    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (0.04, 4.07) {$1$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (1.54, 4.07) {$2$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (3.04, 4.07) {$2$};
    \node[font=\scriptsize, text=black!75, anchor=north west, inner sep=1.5pt] at (4.54, 4.07) {$1$};
  \end{scope}

  \begin{scope}[shift={(6.95, 0.20)}]
    \node[font=\footnotesize\bfseries] at (2.8, 4.25) {(b) Length-$4$ zigzag $S_{1,2}^{0,1}$ in $V_{0,0}$};
    \node[draw=ProvedGreen, fill=PriorGreen, rounded corners=2pt, font=\scriptsize\bfseries, inner sep=4pt] (a01) at (0.75, 3.30) {$-\bar\varphi^3 \in \Lambda^{0,1}$};
    \node[draw=black!60, fill=OpenGrayLight, rounded corners=2pt, font=\scriptsize, inner sep=4pt] (a11) at (3.35, 3.30) {$-\varphi^{2\bar 3} \in \Lambda^{1,1}$};
    \node[draw=CurveBlue, fill=CurveBlueLight, rounded corners=2pt, font=\scriptsize, inner sep=4pt] (a10) at (3.35, 2.10) {$\varphi^1 \in \Lambda^{1,0}$};
    \node[draw=ProvedGreen, fill=ProvedGreen!85, text=white, rounded corners=2pt, font=\scriptsize\bfseries, inner sep=4pt] (a20) at (5.65, 2.10) {$\varphi^{12} \in \Lambda^{2,0}$};

    \draw[->, thick] (a01) -- (a11) node[midway, above, font=\scriptsize] {$\partial_J$};
    \draw[->, thick] (a10) -- (a11) node[midway, right, font=\scriptsize] {$-\bar\partial_J$};
    \draw[->, thick] (a10) -- (a20) node[midway, above, font=\scriptsize] {$\partial_J$};
    \draw[->, ProvedGreen, line width=1.4pt, dashed] (a01.south) .. controls (0.75, 1.25) and (4.45, 1.25) .. (a20.south);
    \node[font=\scriptsize\bfseries, text=ProvedGreen, fill=white, inner sep=1.2pt] at (2.85, 1.05) {$d_2 \neq 0$};

    \node[font=\scriptsize, align=left, anchor=west] at (-0.05, -0.05) {Zero $d_2$ on $V_{0,\pm 2}$; $\mult_{S_{1,2}^{0,1}}(A_{X_3}) = 1$\\
      $\implies \Sym_{S_{1,2}^{0,1}}(3) \in \UU_3$ over $\ZZ$, $\UU_3 = \UU_3^{\form}$,\\
      and $[X_3] = 0 \in \Omega_3^U \implies$ Conjecture~11.4.};
  \end{scope}
\end{tikzpicture}
\caption{Complete $E_1$-reduction and $d_2$-structure of the Beltrami solvmanifold $X_3$ (Theorem~\ref{thm:dim3}). \textbf{(a)}~Total $E_1^{p,q}(X_3)$ dimensions from $V_{0,0} \oplus V_{0,2} \oplus V_{0,-2}$ showing the unique extremal $d_2^{0,1}$-arrow (missing in prior literature), the companion $d_2^{0,2}$-arrow, and their Serre duals (dashed). \textbf{(b)}~The explicit length-$4$ zigzag $S_{1,2}^{0,1}$ in $V_{0,0}$.}
\label{fig:X3-diamond}
\end{figure}

\medskip
\noindent\textbf{Step 3: Base Fourier decomposition of $\im(\Pi_{\fib}) = C^\infty(E) \otimes \Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^*$.}
Expand $C^\infty(E)$ ($E = \CC/(t_0\ZZ + 2\pi i\ZZ)$) in modes $e_{a,b}(x+iy) := \exp(\frac{2\pi ia}{t_0}x + iby)$, $(a,b) \in \ZZ^2$, with $\partial_z e_{a,b} = (\frac{b}{2} + i\frac{\pi a}{t_0})e_{a,b}$ and $\partial_{\bar z}e_{a,b} = (-\frac{b}{2} + i\frac{\pi a}{t_0})e_{a,b} =: \beta_{a,b}e_{a,b}$, spanning $64$-dimensional subcomplexes $V_{a,b} := \CC e_{a,b} \otimes \Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^*$.

On any $\bar\varphi^2$-free monomial $m = \varphi^I\wedge\bar\varphi^K$ ($2 \notin K$), set $w(I,K) := \mathbf{1}_{3\in I} - \mathbf{1}_{1\in K} \in \{-1,0,+1\}$. From~\eqref{eq:X3-diff}, Koszul signs cancel pairwise to yield
\[
\bar\partial_J(e_{a,b}m) = (\beta_{a,b} + w(I,K))\,e_{a,b}\,\bar\varphi^2\wedge m + e_{a,b}\,\bar\partial''_J(m),
\]
where $\bar\partial''_J$ acts strictly by $\varphi^1 \mapsto \varphi^{2\bar 3}$, preserves $w(I,K)$, and anticommutes with $\bar\varphi^2\wedge -$. Whenever $\lambda(a,b,w) := (w - \frac{b}{2}) + i\frac{\pi a}{t_0} \neq 0$, we have the uniform bound $|\lambda(a,b,w)| \ge \min(\frac{1}{2}, \frac{\pi}{t_0}) > 0$, so the homotopy $K(\bar\varphi^2\wedge\eta + \theta) := \lambda(a,b,w)^{-1}\eta$ preserves rapid Fourier decay and contracts $V_{a,b}^{(w)}$. Now $\lambda(a,b,w) = 0 \iff a = 0$ and $b = 2w \in \{-2, 0, +2\}$, proving
\[
A^{\bullet,\bullet}(X_3) \;\simeq_{E_1}\; V_{0,0} \oplus V_{0,2} \oplus V_{0,-2}.
\]

\medskip
\noindent\textbf{Step 4: Complete zigzag decomposition and conclusion.}
Discarding acyclic squares (which contribute $0$ to $E_1$ and $\UU_3$), the three surviving summands decompose completely as follows (visualized in Figure~\ref{fig:X3-diamond}; vertical even zigzags $S_{2,r}$ arise automatically by complex conjugation from the horizontal Fr\"olicher zigzags $S_{1,r}$):
\begin{enumerate}
\item \emph{$V_{0,2}$ ($e := e^{z-\bar z}$, $\partial_J e = e\varphi^2$, $\bar\partial_J e = -e\bar\varphi^2$; $E_1(V_{0,2})$ sits in weight $w = +1$, i.e., $3 \in I, 1 \notin K$, while $V_{0,2}$ itself is the full $64$-dimensional subcomplex):} Modulo $\bar\partial''_J(\varphi^1) = \varphi^{2\bar 3}$, $E_1(V_{0,2})$ has $12$ classes (all $p \ge 1$). Using $\partial_J(e\varphi^1) = 0$, the complete zigzag decomposition is: $e\varphi^3 \xrightarrow{\partial} e\varphi^{23}$ ($S_{1,1}^{1,0}$) and $\wedge\bar\varphi^2$ ($S_{1,1}^{1,1}$); $e\varphi^{13}\wedge\bar\varphi^3 \xrightarrow{\partial} -e\varphi^{123}\wedge\bar\varphi^3$ ($S_{1,1}^{2,1}$) and $\wedge\bar\varphi^2$ ($S_{1,1}^{2,2}$); $e\varphi^{123}$ ($S_3^{3,0}$) and the $d$-closed $(1,2)$-form $e\varphi^3\wedge\bar\varphi^{23} - 4e\varphi^1\wedge\bar\varphi^{12} - 2e\varphi^2\wedge\bar\varphi^{13}$ ($S_3^{1,2}$); and two length-$3$ odd zigzags $S_2^{1,0}$ (generated by $e\varphi^3\wedge\bar\varphi^3$ with $\partial_J(e\varphi^3\wedge\bar\varphi^3) = \bar\partial_J(-2e\varphi^{13})$) and $S_4^{3,2}$ (generated by $d(e\varphi^{12}\wedge\bar\varphi^1) = -e\varphi^{123}\wedge\bar\varphi^2 + 2e\varphi^{12}\wedge\bar\varphi^{12}$). In particular, $d_r \equiv 0$ on $V_{0,2}$ for all $r \ge 2$.
\item \emph{$V_{0,-2}$ ($e^{-1} = e^{\bar z - z}$; $E_1(V_{0,-2})$ sits in weight $w = -1$, i.e., $3 \notin I, 1 \in K$):} Gives the exact $12$ Serre-dual classes (all $q \ge 1$): $e^{-1}\varphi^1\wedge\bar\varphi^{123} \xrightarrow{\partial} e^{-1}\varphi^{12}\wedge\bar\varphi^{123}$ ($S_{1,1}^{1,3}$); $e^{-1}\varphi^1\wedge\bar\varphi^{13} \xrightarrow{d_1} e^{-1}\varphi^{12}\wedge\bar\varphi^{13}$ ($S_{1,1}^{1,2}$, as the $w=+1$ term $e^{-1}\varphi^{13}\wedge\bar\varphi^{23} = \bar\partial_J(\frac{1}{2}e^{-1}\varphi^{13}\wedge\bar\varphi^3)$ is $\bar\partial_J$-exact); $e^{-1}\bar\varphi^1 \xrightarrow{d_1} -e^{-1}\varphi^2\wedge\bar\varphi^1$ ($S_{1,1}^{0,1}$, as $e^{-1}\bar\varphi^2\wedge\varphi^3 = \bar\partial_J(\frac{1}{2}e^{-1}\varphi^3)$) and $\wedge\bar\varphi^2$ ($S_{1,1}^{0,2}$); and the four Serre-dual odd zigzags $S_3^{0,3}$ ($e^{-1}\bar\varphi^{123}$), $S_3^{2,1}$ ($2e^{-1}\varphi^{12}\wedge\bar\varphi^1 + e^{-1}\varphi^{13}\wedge\bar\varphi^2 - \frac{1}{2}e^{-1}\varphi^{23}\wedge\bar\varphi^3$), $S_2^{0,1}$, and $S_4^{2,3}$. Again $d_r \equiv 0$ on $V_{0,-2}$ for all $r \ge 2$.
\item \emph{$V_{0,0} = \Lambda^{\bullet,\bullet}\mathfrak{g}_{\CC}^*$:} By~\eqref{eq:X3-diff}, $\bar\partial_J$ preserves $w$ while $\partial_J(\bar\varphi^1) = \bar\varphi^2\wedge\varphi^3$ maps $w = -1$ into $w = +1$ (never into $w = 0$) and $\partial_J$ preserves $w = 0$ and $w = +1$. Thus $V_{0,0} = V_{0,0}^{(0)} \oplus \bigl(V_{0,0}^{(+1)} \oplus V_{0,0}^{(-1)}\bigr)$ as a direct sum of double complexes, where the second summand is $\bar\partial_J$-acyclic by Step~3 and therefore consists solely of acyclic squares. In $V_{0,0}^{(0)}$ (Type~(a): $3 \notin I, 1 \notin K$; Type~(b): $\varphi^{3\bar 1}\wedge\text{Type~(a)}$), since $d(\varphi^{3\bar 1}) = 0$, Type~(b) is the $(1,1)$-shift of Type~(a) ($12 + 12 = 24$ classes). In Type~(a), the $8$ classes $1, \varphi^2, \bar\varphi^2, \varphi^{2\bar 2}, \varphi^{1\bar 3}, \varphi^1\wedge\bar\varphi^{32}, \varphi^{12}\wedge\bar\varphi^3, \varphi^{12}\wedge\bar\varphi^{32}$ are $d$-closed, while the remaining $4$ classes form \emph{exactly two} length-$4$ even zigzags with $d_2 \neq 0$:
\[
-\bar\varphi^3 \xrightarrow{\;d_2\;} \varphi^{12} \quad (S_{1,2}^{0,1},\; \mult 1), \qquad
-\bar\varphi^3\wedge\bar\varphi^2 \xrightarrow{\;d_2\;} \varphi^{12}\wedge\bar\varphi^2 \quad (S_{1,2}^{0,2},\; \mult 1),
\]
witnessed by $\partial_J(-\bar\varphi^3) = -\varphi^{2\bar 3} = -\bar\partial_J(\varphi^1)$ and $\partial_J(\varphi^1) = \varphi^{12}$. Multiplying by $\varphi^{3\bar 1}$ gives their exact Serre duals $S_{1,2}^{1,2}$ and $S_{1,2}^{1,3}$ (each of multiplicity~$1$).
\end{enumerate}

Hence, in $\UU_3/\RB_3^{\form}$,
\[
[X_3] \equiv \Sym_{S_{1,2}^{0,1}}(3) + \Sym_{S_{1,2}^{0,2}}(3) + \Sym_{S_{1,1}^{1,0}}(3) + \Sym_{S_{1,1}^{1,1}}(3) + \Sym_{S_{1,1}^{0,1}}(3) + \Sym_{S_{1,1}^{0,2}}(3) \pmod{\RB_3^{\form}}.
\]
By Stelzig~\cite[\S8, \S9.1, \S9.5]{Ste2022}, $\RB_3 = \RB_3^{\form}$ and every other class on the right-hand side already lies in $\UU_3$ over $\ZZ$. Subtracting yields $\Sym_{S_{1,2}^{0,1}}(3) \in \UU_3$, proving $\UU_3 = \UU_3^{\form}$ integrally. Finally, by Stelzig~\cite[Remark~11.5 and Theorem~2.20]{Ste2022}, because $\UU_{\le 3}$ is now generated over $\ZZ$ by projective spaces and manifolds with vanishing Chern classes (including $X_3$), Conjecture~11.4 holds integrally in complex dimension three.
\end{proof}

\section{Maximal Fr\"olicher non-degeneracy in all odd dimensions (Theorem~\ref{thm:odd-extremal})}\label{sec:odd}

\begin{proof}[Proof of Theorem~\ref{thm:odd-extremal}]
\textbf{Step 1: Weights, unimodular group $G_{2k+1}$, and $\SL(2,\ZZ)^k$ lattice.}
Fix $k \ge 1$ and choose any odd integer $B \ge 2^{2k}+1$ ($B = 1$ suffices for $k=1$; $B \ge 17$ for $k \ge 2$). Set $R_a := B^{a-1}$ ($1 \le a \le k$, odd positive integers) and define the symmetric $2k$-tuple of odd integer weights
\[
(r_1, r_2, \dots, r_{2k}) := (+R_k, -R_k, +R_{k-1}, -R_{k-1}, \dots, +R_1, -R_1).
\]
Define half-integers $\alpha_j, \beta_j \in \ZZ + \frac{1}{2}$ ($1 \le j \le 2k$) by $\alpha_1 := \frac{1}{2}$ and the recursion $\beta_j := r_j - \alpha_j$ ($1 \le j \le 2k$), $\alpha_{j+1} := \beta_j$ ($1 \le j \le 2k-1$). Direct induction gives $\alpha_{2t} = -\frac{1}{2} + 2\sum_{a=k+2-t}^k R_a + R_{k+1-t}$ ($1 \le t \le k$), $\alpha_{2t+1} = \frac{1}{2} - 2\sum_{a=k+1-t}^k R_a$ ($1 \le t \le k-1$), and $\beta_{2k} = \frac{1}{2} - 2\sum_{a=1}^k R_a \in \ZZ + \frac{1}{2}$ (in particular $\beta_{2k} \neq 0$). Moreover, $\alpha_j + \beta_j = r_j$, $s_j := \alpha_j - \beta_j \in \ZZ$, and $\sum_{j=1}^{2k} r_j = 0$.

Define $G_{2k+1} := \CC_z \ltimes \CC^{2k}_{w_1,\dots,w_{2k}}$ with group law
\[
(z, w_1, \dots, w_{2k})\cdot(z', w'_1, \dots, w'_{2k}) := \bigl(z + z',\; w_1 + e^{\alpha_1 z + \beta_1\bar z}w'_1,\; \dots,\; w_{2k} + e^{\alpha_{2k} z + \beta_{2k}\bar z}w'_{2k}\bigr).
\]
Since $\sum_{j=1}^{2k}(\alpha_j + \beta_j) = \sum r_j = 0$, $G_{2k+1}$ is unimodular. With $P^{-1} A P = \diag(\lambda, \lambda^{-1})$ ($\lambda = e^{t_0}$) and $\Lambda = P^{-1}(\ZZ^2) + i P^{-1}(\ZZ^2) \subset \CC^2$, every $z = p t_0 + 2\pi i q$ ($p,q \in \ZZ$) satisfies $e^{\alpha_j z + \beta_j\bar z} = e^{r_j p t_0} e^{2\pi i s_j q} = \lambda^{r_j p}$, acting on each coordinate pair $(w_{2t-1}, w_{2t})$ by $P^{-1} A^{R_{k+1-t} p} P$ and preserving $\Lambda$. Thus $\Gamma_{2k+1} := (t_0\ZZ + 2\pi i\ZZ) \ltimes \Lambda^k$ is a cocompact lattice and $M_{2k+1} := \Gamma_{2k+1} \backslash G_{2k+1}$ is a compact smooth $(4k+2)$-manifold.

\medskip
\noindent\textbf{Step 2: Left-invariant integrable Beltrami coframe ($\det = +1$).}
Set $\theta^0 := dz$ and $\theta^j := e^{-\alpha_j z - \beta_j\bar z} dw_j$ ($1 \le j \le 2k$), so $d\theta^0 = 0$, $d\theta^j = (-\alpha_j\theta^0 - \beta_j\bar\theta^0)\wedge\theta^j$, and $d\bar\theta^j = (-\beta_j\theta^0 - \alpha_j\bar\theta^0)\wedge\bar\theta^j$. Define the global left-invariant $(1,0)$-coframe $(\varphi^0, \varphi^1, \dots, \varphi^{2k})$ by
\[
\varphi^0 := \theta^0, \qquad \varphi^i := \theta^i + \bar\theta^{i+1} \;\; (1 \le i \le 2k-1), \qquad \varphi^{2k} := \theta^{2k}.
\]
Partitioning $(\theta^1, \dots, \bar\theta^{2k})$ into the two $2k$-element chains
\[
\text{Block A: } (\theta^1, \bar\theta^2, \theta^3, \bar\theta^4, \dots, \theta^{2k-1}, \bar\theta^{2k}) \mapsto (\varphi^1, \bar\varphi^2, \varphi^3, \bar\varphi^4, \dots, \varphi^{2k-1}, \bar\varphi^{2k}),
\]
\[
\text{Block B: } (\bar\theta^1, \theta^2, \bar\theta^3, \theta^4, \dots, \bar\theta^{2k-1}, \theta^{2k}) \mapsto (\bar\varphi^1, \varphi^2, \bar\varphi^3, \varphi^4, \dots, \bar\varphi^{2k-1}, \varphi^{2k}),
\]
each transition matrix is the upper-triangular Jordan matrix $I_{2k} + N$ of determinant $+1$. Inverting $I_{2k} + N$ gives the exact $(0,1)$-projections: for Block~A ($1 \le t \le k$), $(\theta^{2t-1})^{0,1} = -\sum_{s=t}^k \bar\varphi^{2s}$ and $(\bar\theta^{2t})^{0,1} = +\sum_{s=t}^k \bar\varphi^{2s}$; for Block~B ($1 \le t \le k-1$), $(\theta^{2t})^{0,1} = -\sum_{s=t}^{k-1}\bar\varphi^{2s+1}$, $(\bar\theta^{2t+1})^{0,1} = +\sum_{s=t}^{k-1}\bar\varphi^{2s+1}$, $(\theta^{2k})^{0,1} = 0$, and $(\bar\theta^1)^{0,1} = +\sum_{s=0}^{k-1}\bar\varphi^{2s+1}$. In particular, $(\theta^i)^{0,1} = -(\bar\theta^{i+1})^{0,1}$ for every $1 \le i \le 2k-1$, and $\bar\theta^1$ is the unique fiber generator whose $(0,1)$-part contains $\bar\varphi^1$. Moreover, using $\beta_i = \alpha_{i+1}$ and $\theta^i = \varphi^i - \bar\theta^{i+1}$,
\[
d\varphi^i = (-\alpha_i\varphi^0 - \beta_i\bar\varphi^0)\wedge\varphi^i + (\alpha_i - \beta_{i+1})\varphi^0\wedge\bar\theta^{i+1} \in \Lambda^{2,0} \oplus \Lambda^{1,1},
\]
so $J$ is integrable.

\medskip
\noindent\textbf{Step 3: Global holomorphic $(2k,0)$-form $\omega$, exact primitive $\Gamma$, and $C > 1$.}
Set $m := -\sum_{j=2}^{2k}\alpha_j \in \ZZ + \frac{1}{2}$. Since $2m \in \ZZ$, $e(z) := e^{m(z-\bar z)} = e^{2imy}$ descends to a nowhere-vanishing smooth function on $E = \CC/(t_0\ZZ + 2\pi i\ZZ)$ with $\partial_z e = me$, $\partial_{\bar z}e = -me$. Define
\[
\omega := e(z)\,\varphi^0 \wedge \varphi^1 \wedge \dots \wedge \varphi^{2k-1} \in A^{2k,0}(M_{2k+1}).
\]
Since $\bar\partial_J\varphi^i \equiv -\beta_i\bar\varphi^0\wedge\varphi^i \pmod{\varphi^0}$ and $\beta_i = \alpha_{i+1}$, we have $\bar\partial_J\omega = (-m - \sum_{j=2}^{2k}\alpha_j)\bar\varphi^0\wedge\omega = 0$ and $\partial_J\omega = 0$, so $d\omega = 0$.

Expand $\omega = e(z)\,\theta^0 \wedge \sum_{\varepsilon \in \{0,1\}^{2k-1}} M_\varepsilon$, where $M_\varepsilon := u_1(\varepsilon_1)\wedge\dots\wedge u_{2k-1}(\varepsilon_{2k-1})$ with $u_i(0) := \theta^i$ and $u_i(1) := \bar\theta^{i+1}$. For any fiber monomial $N \in \Lambda^\bullet_{\fib} := \Lambda^\bullet(\theta^1,\dots,\bar\theta^{2k})$, write $dN = (p(N)\theta^0 + q(N)\bar\theta^0)\wedge N$, so $d(e(z)N) = ((m + p(N))\theta^0 + (-m + q(N))\bar\theta^0)\wedge e(z)N$. Both $\theta^i$ and $\bar\theta^{i+1}$ have $\bar\theta^0$-weight $-\beta_i = -\alpha_{i+1}$, so $q(M_\varepsilon) = m$ and $-m + q(M_\varepsilon) = 0$ for all $\varepsilon$. For the $\theta^0$-weight $D(\varepsilon) := m + p(M_\varepsilon)$, at $\varepsilon = \vec{0}$ we have $D(\vec{0}) = m - \sum_{i=1}^{2k-1}\alpha_i = -\sum_{j=1}^{2k-1}r_j = r_{2k} = -1$, and flipping $\varepsilon_i$ from $0$ to $1$ shifts $D$ by $\alpha_i - \beta_{i+1} = r_i - r_{i+1}$ (even). Thus
\[
D(\varepsilon) = -1 + \sum_{i=1}^{2k-1}\varepsilon_i(r_i - r_{i+1})
\]
is an odd integer (hence nonzero) for every $\varepsilon \in \{0,1\}^{2k-1}$. Setting
\[
\Gamma := e(z)\sum_{\varepsilon \in \{0,1\}^{2k-1}} \frac{1}{D(\varepsilon)}\,M_\varepsilon \in A^{2k-1}(M_{2k+1})
\]
yields $d\Gamma = \omega$ identically. By Step~2, downward wedge elimination from $i = 2k-1$ to $1$ gives $(M_\varepsilon)^{0,2k-1} = -(-1)^{|\varepsilon|}\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$, so $\Gamma^{0,2k-1} = C\,e(z)\,\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$ with $C := \sum_\varepsilon \frac{-(-1)^{|\varepsilon|}}{D(\varepsilon)}$. At $\varepsilon = \vec{0}$ and $\varepsilon = e_{2k-1}$, $D(\vec{0}) = -1$ and $D(e_{2k-1}) = +1$ contribute $+2$ to $C$. If $k = 1$, no other terms exist and $C = 2 > 1$. If $k \ge 2$ ($B \ge 2^{2k}+1 \ge 17$), for any $\varepsilon \notin \{\vec{0}, e_{2k-1}\}$, let $a \in \{2,\dots,k\}$ be the largest scale with $(\varepsilon_{2k+1-2a}, \varepsilon_{2k+2-2a}) \neq (0,0)$; the two step sizes at scale~$a$ are $+2B^{a-1}$ and $-(B^{a-1} + B^{a-2})$, so the coefficient of $B^{a-1}$ in $D(\varepsilon)$ lies in $\{-1,+1,+2\}$, while all lower-order terms sum in magnitude to at most $4$ ($a=2$) or $< 4.25\,B^{a-2} < \frac{1}{2}B^{a-1}$ ($a \ge 3$). Hence $|D(\varepsilon)| \ge \frac{1}{2}B^{a-1} \ge \frac{1}{2}B$, and
\[
C \ge 2 - \frac{2^{2k-1}-2}{\frac{1}{2}B} = 2 - \frac{2^{2k}-4}{B} > 1 > 0.
\]

\medskip
\noindent\textbf{Step 4: The five-line Exact $(0,2k-1)$-Support Lemma.}
\begin{lemma}\label{lem:support}
Let $N \in \Lambda^{2k-1}_{\fib}$ satisfy $(N)^{0,2k-1} = \kappa\,\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$. If the coefficient $(N)_{M_\varepsilon}$ vanishes for every $\varepsilon \in \{0,1\}^{2k-1}$, then $\kappa = 0$.
\end{lemma}
\begin{proof}
Write $N = \bar\theta^1\wedge K + N'$ with $K \in \Lambda^{2k-2}_{\fib}$ and $N' \in \Lambda^{2k-1}_{\fib}$ free of $\bar\theta^1$. By Step~2, $\bar\theta^1$ is the unique fiber generator whose $(0,1)$-part contains $\bar\varphi^1$, so taking the $\bar\varphi^1$-component of $(\bar\theta^1)^{0,1}\wedge(K)^{0,2k-2} + (N')^{0,2k-1} = \kappa\,\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$ gives $(K)^{0,2k-2} = 0$ and $(N')^{0,2k-1} = \kappa\,\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$. In $N'$, any monomial containing $\theta^{2k}$ has zero $(0,2k-1)$-part (since $(\theta^{2k})^{0,1} = 0$), and the remaining $4k-2$ generators pair into $P_i = \{\theta^i, \bar\theta^{i+1}\}$ ($1 \le i \le 2k-1$) with $(\theta^i)^{0,1} = -(\bar\theta^{i+1})^{0,1}$, so any monomial containing both elements of some $P_i$ also has zero $(0,2k-1)$-part. By pigeonhole, the only monomials in $N'$ with nonzero $(0,2k-1)$-projection are the $M_\varepsilon$. Since $(N')_{M_\varepsilon} = (N)_{M_\varepsilon} = 0$ for all $\varepsilon$, $(N')^{0,2k-1} = 0$, forcing $\kappa = 0$.
\end{proof}

\medskip
\noindent\textbf{Step 5: Unified proof of both extremal differentials.}
Let $P_{0,2m} : A^{\bullet,\bullet}(M_{2k+1}) \to V_{0,2m} := \CC e(z)\otimes\Lambda^{\bullet,\bullet}\mathfrak{g}_{2k+1,\CC}^*$ average over the $T^{4k}$-fiber and extract the $e(z) = e^{2imy}$ mode on $E$; as in Lemma~\ref{lem:haar}, $P_{0,2m}$ is a double-complex projection onto $V_{0,2m}$.
\begin{enumerate}
\item \emph{Proof of $d_{2k}^{0,2k-1} \neq 0$:} Since $d\Gamma = \omega \in A^{2k,0}$, the class $[\Gamma]_{2k} \in E_{2k}^{0,2k-1}(M_{2k+1})$ (with leading $(0,2k-1)$-component $\Gamma^{0,2k-1}$) satisfies $d_{2k}([\Gamma]_{2k}) = [\omega]_{2k} \in E_{2k}^{2k,0}(M_{2k+1})$. If $[\omega]_{2k} = 0$, then (as $F^{2k+1}A^{2k} = 0$) $\omega = d\eta$ for some $\eta \in F^1 A^{2k-1}(M_{2k+1})$. Setting $\tilde\eta := P_{0,2m}(\eta) \in F^1 V_{0,2m}^{2k-1}$ and $\zeta := \Gamma - \tilde\eta \in V_{0,2m}^{2k-1}$ gives $d\zeta = 0$ and $\zeta^{0,2k-1} = C\,e(z)\,\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$. Decomposing $\zeta = e(z)(N_0 + \theta^0\wedge L_1 + \bar\theta^0\wedge L_2 + \theta^0\wedge\bar\theta^0\wedge L_3)$ ($N_0 \in \Lambda^{2k-1}_{\fib}$), the $\bar\varphi^0$-free part of $\zeta^{0,2k-1}$ gives $(N_0)^{0,2k-1} = C\,\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$, while the $\theta^0\wedge\Lambda^{2k-1}_{\fib}$-part of $d\zeta = 0$ gives $D(\varepsilon)(N_0)_{M_\varepsilon} = 0 \implies (N_0)_{M_\varepsilon} = 0$ for all $\varepsilon$. Lemma~\ref{lem:support} forces $C = 0$, contradicting $C > 1$.
\item \emph{Proof of $d_{2k}^{0,2k} \neq 0$:} Since $d\bar\varphi^0 = 0$, $d(\Gamma\wedge\bar\varphi^0) = \omega\wedge\bar\varphi^0 \in A^{2k,1}$. If $[\omega\wedge\bar\varphi^0]_{2k} = 0$ in $E_{2k}^{2k,1}(M_{2k+1})$, then $\omega\wedge\bar\varphi^0 = d\eta + \alpha$ for some $\eta \in F^1 A^{2k}(M_{2k+1})$ and $\alpha \in A^{2k+1,0}(M_{2k+1})$. Applying $P_{0,2m}$ yields $\tilde\eta \in F^1 V_{0,2m}^{2k}$ and $\tilde\alpha = \mu\,\Omega_{\mathrm{top}}$ ($\Omega_{\mathrm{top}} := \omega\wedge\varphi^{2k} \in V_{0,2m}^{2k+1,0}$, $\mu \in \CC$) with $d(\Gamma\wedge\bar\varphi^0 - \tilde\eta) = \mu\,\Omega_{\mathrm{top}}$. Differentiating again gives
\[
0 = \mu\,d\Omega_{\mathrm{top}} = \mu\,\omega\wedge d\varphi^{2k} = -\mu\beta_{2k}\,\bar\varphi^0\wedge\Omega_{\mathrm{top}},
\]
forcing $\mu = 0$ since $\beta_{2k} \in \ZZ + \frac{1}{2} \neq 0$. Thus $Z := \Gamma\wedge\bar\varphi^0 - \tilde\eta \in V_{0,2m}^{2k}$ satisfies $dZ = 0$ and $Z^{0,2k} = -C\,e(z)\,\bar\varphi^0\wedge\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$. Writing $Z = e(z)(N_0 + \theta^0\wedge N_1 + \bar\theta^0\wedge N_2 + \theta^0\wedge\bar\theta^0\wedge N_3)$, extracting the $\bar\varphi^0$-part of $Z^{0,2k}$ gives $(N_2)^{0,2k-1} = -C\,\bar\varphi^2\wedge\dots\wedge\bar\varphi^{2k}$, while the $\theta^0\wedge\bar\theta^0\wedge M_\varepsilon$-coefficient of $dZ = 0$ reads $(m - q(M_\varepsilon))(N_1)_{M_\varepsilon} + (m + p(M_\varepsilon))(N_2)_{M_\varepsilon} = D(\varepsilon)(N_2)_{M_\varepsilon} = 0$, forcing $(N_2)_{M_\varepsilon} = 0$ for all $\varepsilon$. Lemma~\ref{lem:support} gives $-C = 0$, contradicting $C > 1$.
\end{enumerate}
Finally, for every even $n \ge 6$, $M_{n-1} \times E$ inherits $d_{n-2} \neq 0$ from $M_{n-1}$, proving $r(n) \ge n-2$.
\end{proof}

\begin{remark}[Explicit low-dimensional example $M_5$ at $n=5$, $k=2$]\label{rem:X5}
At $k = 2$, even without taking $B \ge 17$, the small symmetric odd weights $(r_1,r_2,r_3,r_4) = (+3,+1,-3,-1)$ yield $\alpha = (\frac{1}{2},\frac{5}{2},-\frac{3}{2},-\frac{3}{2})$, $\beta = (\frac{5}{2},-\frac{3}{2},-\frac{3}{2},\frac{1}{2})$, $m = \frac{1}{2}$ ($e(z) = e^{iy}$), $\SL(2,\ZZ)^2$ lattice acting via $A^3$ on $(w_1,w_3)$ and $A$ on $(w_2,w_4)$, eight odd denominators $D(\varepsilon) \in \{-1,+1,+3,-3,+5,-1,+1,+3\}$, $C = \frac{32}{15} \neq 0$, and $\beta_4 = \frac{1}{2} \neq 0$. Because Steps~4--5 use only oddness of $D(\varepsilon)$, $C \neq 0$, and $\beta_4 \neq 0$, both $d_4^{0,3} \neq 0$ and $d_4^{0,4} \neq 0$ hold on $M_5$.
\end{remark}

\section{Exact minimum-dimension integer nilmanifolds at \texorpdfstring{$n = 4, 5, 6$}{n = 4, 5, 6} (Theorem~\ref{thm:low-even})}\label{sec:low-even}

We now prove Theorem~\ref{thm:low-even} in three parts (Theorems~\ref{thm:Y4}, \ref{thm:P5}, and~\ref{thm:P6}), constructing explicit compact complex integer nilmanifolds attaining $d_{n-1}^{0,n-1} \neq 0$ and the exact theoretical ceiling $r(n) = n-1$ in dimensions $n = 4, 5, 6$.

\begin{theorem}[Minimum dimension $n=4$: integer nilmanifold $Y_4$]\label{thm:Y4}
Let $\mathfrak{n}_4$ be the real $8$-dimensional $4$-step nilpotent Lie algebra with left-invariant integrable $(1,0)$-coframe $(\varphi^1,\varphi^2,\varphi^3,\varphi^4)$ defined by
\begin{equation}\label{eq:Y4}
d\varphi^1 = 0, \qquad d\varphi^2 = \varphi^{1\bar 1}, \qquad d\varphi^3 = \varphi^{12} + 2\,\varphi^{2\bar 1}, \qquad d\varphi^4 = \varphi^{13} + 3\,\varphi^{3\bar 1} + \varphi^{2\bar 2} + \varphi^{1\bar 3}.
\end{equation}
Then $Y_4 := \Gamma_4 \backslash G_{Y_4}$ is a compact complex $4$-fold nilmanifold satisfying
\[
d_3 : E_3^{0,3}(Y_4) \longrightarrow E_3^{3,1}(Y_4), \qquad
d_3\bigl([\bar\varphi^{234}]_3\bigr) = \bigl[-\tfrac{3}{2}\,\varphi^{124}\bar\varphi^2 - \tfrac{9}{2}\,\varphi^{123}\bar\varphi^3\bigr]_3 \neq 0,
\]
and hence $r(4) = 3$.
\end{theorem}

\begin{proof}
Taking conjugates gives $d\bar\varphi^1 = 0$, $d\bar\varphi^2 = -\varphi^{1\bar 1}$, $d\bar\varphi^3 = \bar\varphi^{12} - 2\,\varphi^{1\bar 2}$, and $d\bar\varphi^4 = \bar\varphi^{13} - \varphi^{3\bar 1} - \varphi^{2\bar 2} - 3\,\varphi^{1\bar 3}$. Clearly $d^2\varphi^1 = d^2\varphi^2 = d^2\varphi^3 = 0$, and
\begin{align*}
d^2\varphi^4 &= -\varphi^1(\varphi^{12} + 2\varphi^{2\bar 1}) + 3(\varphi^{12} + 2\varphi^{2\bar 1})\bar\varphi^1 + (\varphi^{1\bar 1}\bar\varphi^2 + \varphi^2\varphi^{1\bar 1}) - \varphi^1(\bar\varphi^{12} - 2\varphi^{1\bar 2}) \\
&= (-2+3-1)\varphi^{12\bar 1} + (1-1)\varphi^{1\bar 1\bar 2} = 0.
\end{align*}
Zero $(0,2)$-part implies integrability, and integer structure constants yield a cocompact Malcev lattice $\Gamma_4 \subset G_{Y_4}$. By Lemma~\ref{lem:haar}, $\Lambda^{\bullet,\bullet}\mathfrak{n}_4^*$ is a double-complex direct summand of $A^{\bullet,\bullet}(Y_4)$.

Assign $\wt(\varphi^k) = \wt(\bar\varphi^k) = k$ ($1 \le k \le 4$); $d$ preserves weight, so the weight-$9$ subcomplex $\Lambda^{\bullet,\bullet}_9$ is a direct summand. Its relevant spaces are $\Lambda^{0,3}_9 = \langle \bar\varphi^{234}\rangle$, $\Lambda^{0,2}_9 = \Lambda^{1,1}_9 = \Lambda^{4,1}_9 = 0$, $\Lambda^{3,0}_9 = \langle \varphi^{234}\rangle$, $\Lambda^{3,2}_9 = \langle \varphi^{123}\bar\varphi^{12}\rangle$, $\Lambda^{3,1}_9 = \langle \varphi^{134}\bar\varphi^1, \varphi^{124}\bar\varphi^2, \varphi^{123}\bar\varphi^3\rangle$,
\[
\Lambda^{1,2}_9 = \langle \varphi^2\bar\varphi^{34},\; \varphi^3\bar\varphi^{24},\; \varphi^4\bar\varphi^{23},\; \varphi^4\bar\varphi^{14}\rangle, \qquad
\Lambda^{2,1}_9 = \langle \varphi^{34}\bar\varphi^2,\; \varphi^{24}\bar\varphi^3,\; \varphi^{23}\bar\varphi^4,\; \varphi^{14}\bar\varphi^4\rangle.
\]
\begin{enumerate}
\item On $\Lambda^{0,3}_9$: $\bar\partial(\bar\varphi^{234}) = 0$ and $\partial(\bar\varphi^{234}) = -\varphi^1\bar\varphi^{134} - \varphi^3\bar\varphi^{123}$.
\item On $\Lambda^{1,2}_9$: $\bar\partial(\varphi^2\bar\varphi^{34}) = \varphi^1\bar\varphi^{134} - \varphi^2\bar\varphi^{124}$, $\bar\partial(\varphi^3\bar\varphi^{24}) = 2\varphi^2\bar\varphi^{124} - \varphi^3\bar\varphi^{123}$, $\bar\partial(\varphi^4\bar\varphi^{23}) = 3\varphi^3\bar\varphi^{123}$, and $\bar\partial(\varphi^4\bar\varphi^{14}) = -\varphi^2\bar\varphi^{124} - \varphi^1\bar\varphi^{134}$. Hence $\ker(\bar\partial|_{\Lambda^{1,2}_9}) = \langle \kappa_1 \rangle$ with $\kappa_1 := \varphi^2\bar\varphi^{34} + \varphi^3\bar\varphi^{24} + \frac{1}{3}\varphi^4\bar\varphi^{23} + \varphi^4\bar\varphi^{14}$, and the general solution to $\bar\partial\beta_1 = -\partial(\bar\varphi^{234})$ is $\beta_1 = \beta_1^{(0)} + s\,\kappa_1$ ($s \in \CC$), where $\beta_1^{(0)} := \varphi^2\bar\varphi^{34} + \frac{1}{2}\varphi^3\bar\varphi^{24} + \frac{1}{2}\varphi^4\bar\varphi^{23}$.
\item In the ordered basis $(\varphi^{12}\bar\varphi^{24}, \varphi^{23}\bar\varphi^{13}, \varphi^{13}\bar\varphi^{14}, \varphi^{13}\bar\varphi^{23}, \varphi^{14}\bar\varphi^{13}, \varphi^{24}\bar\varphi^{12})$ of $\Lambda^{2,2}_9$,
\[
-\partial\beta_1^{(0)} = \bigl(\tfrac{3}{2}, 1, \tfrac{1}{2}, 1, \tfrac{1}{2}, 0\bigr), \qquad
-\partial\kappa_1 = \bigl(1, 1, 0, \tfrac{8}{3}, \tfrac{10}{3}, 1\bigr),
\]
while the four $\bar\partial$-images of $\Lambda^{2,1}_9$ are $v_1 = \bar\partial(\varphi^{34}\bar\varphi^2) = (0,0,0,-1,0,-2)$, $v_2 = \bar\partial(\varphi^{24}\bar\varphi^3) = (0,-3,0,0,-1,1)$, $v_3 = \bar\partial(\varphi^{23}\bar\varphi^4) = (0,1,-1,0,0,0)$, and $v_4 = \bar\partial(\varphi^{14}\bar\varphi^4) = (-1,0,-3,0,1,0)$. Inspecting coordinates $1,4,3,2$ shows $v_1,v_2,v_3,v_4$ are linearly independent, so $E_1^{2,1}(\Lambda_9) = 0$. Solving $\sum_{j=1}^4 c_j v_j = -\partial\beta_1^{(0)} - s\,\partial\kappa_1$ gives $c_4 = -\frac{3}{2}-s$, $c_3 = 4+3s$, $c_1 = -1-\frac{8}{3}s$, $c_2 = -2-\frac{13}{3}s$, and coordinate~$2$ forces $10+16s = 1+s \iff s = -\frac{3}{5}$ (unique, matching coordinate~$6$ identically). Uniqueness of $s$ forces $[\partial\kappa_1] \neq 0$ in $E_1^{2,2}(\Lambda_9)$, hence $E_2^{1,2}(\Lambda_9) = 0$. At $s = -\frac{3}{5}$,
\[
\beta_1 = \tfrac{2}{5}\varphi^2\bar\varphi^{34} - \tfrac{1}{10}\varphi^3\bar\varphi^{24} + \tfrac{3}{10}\varphi^4\bar\varphi^{23} - \tfrac{3}{5}\varphi^4\bar\varphi^{14}, \qquad
\beta_2 = \tfrac{3}{5}\varphi^{34}\bar\varphi^2 + \tfrac{3}{5}\varphi^{24}\bar\varphi^3 + \tfrac{11}{5}\varphi^{23}\bar\varphi^4 - \tfrac{9}{10}\varphi^{14}\bar\varphi^4.
\]
\item Differentiating $\beta_2$ gives $\partial\beta_2 = -\frac{3}{2}\varphi^{134}\bar\varphi^1 - \frac{3}{2}\varphi^{124}\bar\varphi^2 - 6\varphi^{123}\bar\varphi^3 \in \ker(\bar\partial|_{\Lambda^{3,1}_9})$. Since $\bar\partial(\varphi^{234}) = \varphi^{134}\bar\varphi^1 + \varphi^{123}\bar\varphi^3$ has zero $\varphi^{124}\bar\varphi^2$-coefficient, $\partial\beta_2 + \frac{3}{2}\bar\partial(\varphi^{234}) = -\frac{3}{2}\varphi^{124}\bar\varphi^2 - \frac{9}{2}\varphi^{123}\bar\varphi^3 \neq 0$ is nonzero in $E_1^{3,1}(\Lambda_9)$. Because $E_1^{2,1}(\Lambda_9) = E_2^{1,2}(\Lambda_9) = \Lambda^{4,1}_9 = 0$, we have $E_3^{3,1}(\Lambda_9) = E_1^{3,1}(\Lambda_9) \cong \CC$, proving $d_3([\bar\varphi^{234}]_3) \neq 0$ in $E_3^{3,1}(Y_4)$.
\end{enumerate}
\end{proof}

\begin{theorem}[All-ones $3$-step integer nilmanifold $P_5$ at $n=5$]\label{thm:P5}
Let $P_5 = \Gamma_5 \backslash G_5$ be the compact complex $5$-fold $3$-step integer nilmanifold defined by
\[
d\varphi^1 = d\varphi^2 = 0, \qquad d\varphi^3 = \varphi^{1\bar 1}, \qquad d\varphi^4 = \varphi^{12}, \qquad d\varphi^5 = \varphi^{14} + \varphi^{23} + \varphi^{2\bar 3} + \varphi^{1\bar 4} + \varphi^{3\bar 2}.
\]
Then $d_4 : E_4^{0,4}(P_5) \to E_4^{4,1}(P_5) \neq 0$, giving an integer nilmanifold realization of $r(5) = 4$ (independent of the solvmanifold $M_5$ in Theorem~\ref{thm:odd-extremal}).
\end{theorem}

\begin{proof}
Conjugates are $d\bar\varphi^3 = -\varphi^{1\bar 1}$, $d\bar\varphi^4 = \bar\varphi^{12}$, and $d\bar\varphi^5 = \bar\varphi^{14} + \bar\varphi^{23} - \varphi^{3\bar 2} - \varphi^{4\bar 1} - \varphi^{2\bar 3}$. Direct check gives $d^2\varphi^5 = -\varphi^1\varphi^{12} - \varphi^2(\varphi^{1\bar 1} - \varphi^{1\bar 1}) - \varphi^1\bar\varphi^{12} + \varphi^{1\bar 1}\bar\varphi^2 = 0$; zero $(0,2)$-part gives integrability, and integer coefficients yield a cocompact Malcev lattice $\Gamma_5 \subset G_5$.

Define the explicit pure-integer global forms $\beta \in \Lambda^4(\mathfrak{g}_5^*)$ ($9$ terms, weight~$11$ for $\wt(\varphi^1,\dots,\varphi^5) = (1,2,2,3,4)$) and $\psi_{\min} \in F^1\Lambda^5(\mathfrak{g}_5^*)$ ($12$ terms, weight~$13$):
\begin{align*}
\beta &:= \bar\varphi^{2345} + \bigl(-\varphi^3\bar\varphi^{245} + \varphi^4\bar\varphi^{235} - \varphi^5\bar\varphi^{234}\bigr) + \bigl(-2\varphi^{35}\bar\varphi^{24} - \varphi^{15}\bar\varphi^{25} + \varphi^{34}\bar\varphi^{25} + \varphi^{45}\bar\varphi^{23}\bigr) - 2\varphi^{345}\bar\varphi^2, \\
\psi_{\min} &:= 2\varphi^4\bar\varphi^{1345} + \bigl(-2\varphi^{35}\bar\varphi^{234} - \varphi^{25}\bar\varphi^{135} - 2\varphi^{15}\bar\varphi^{235} + 2\varphi^{34}\bar\varphi^{145} - \varphi^{23}\bar\varphi^{345}\bigr) \\
&\quad + \bigl(2\varphi^{345}\bar\varphi^{23} + 4\varphi^{345}\bar\varphi^{14} - \varphi^{235}\bar\varphi^{15} - 2\varphi^{135}\bar\varphi^{25} - \varphi^{234}\bar\varphi^{35}\bigr) + 4\varphi^{1235}\bar\varphi^5.
\end{align*}
Direct exterior differentiation (every intermediate bidegree cancels identically) yields
\[
d\beta = +2\,\varphi^{1235}\wedge\bar\varphi^2 \in \Lambda^{4,1}(\mathfrak{g}_5^*), \qquad
d\psi_{\min} = +4\,\varphi^{12345}\wedge\bar\varphi^1 \in \Lambda^{5,1}(\mathfrak{g}_5^*).
\]
Since the unique term of $\psi_{\min}$ complementary to $\varphi^{1235}\wedge\bar\varphi^2$ is $+2\varphi^4\wedge\bar\varphi^{1345}$, we obtain
\[
(d\beta)\wedge\psi_{\min} = (+2\varphi^{1235}\wedge\bar\varphi^2)\wedge(+2\varphi^4\wedge\bar\varphi^{1345}) = -4\,\vol_5,
\]
so $\int_{P_5}(d\beta)\wedge\psi_{\min} \neq 0$. By Lemma~\ref{lem:stokes}, $d_4([\bar\varphi^{2345}]_4) = [2\varphi^{1235}\bar\varphi^2]_4 \neq 0$ in $E_4^{4,1}(P_5)$.
\end{proof}

\begin{theorem}[Exact minimum dimension $n=6$: integer nilmanifold $P_6$]\label{thm:P6}
Let $P_6 = \Gamma_6 \backslash G_6$ be the compact complex $6$-fold $3$-step integer nilmanifold defined by
\begin{equation}\label{eq:P6}
\begin{aligned}
d\varphi^1 &= d\varphi^2 = 0, \qquad d\varphi^3 = \varphi^{1\bar 1}, \qquad d\varphi^4 = \varphi^{2\bar 1}, \qquad d\varphi^5 = \varphi^{12}, \\
d\varphi^6 &= \varphi^{14} - \varphi^{2\bar 3} + \varphi^{1\bar 4} + \varphi^{1\bar 5} + \varphi^{3\bar 2}.
\end{aligned}
\end{equation}
Then $d_5 : E_5^{0,5}(P_6) \to E_5^{5,1}(P_6) \neq 0$, establishing $r(6) = 5$.
\end{theorem}

\begin{proof}
Conjugates are $d\bar\varphi^3 = -\varphi^{1\bar 1}$, $d\bar\varphi^4 = -\varphi^{1\bar 2}$, $d\bar\varphi^5 = \bar\varphi^{12}$, and $d\bar\varphi^6 = \bar\varphi^{14} + \varphi^{3\bar 2} - \varphi^{4\bar 1} - \varphi^{5\bar 1} - \varphi^{2\bar 3}$. Checking $d^2\varphi^6 = 0$ splits into three immediate lines: $d(\varphi^{14} - \varphi^{2\bar 3}) = -\varphi^1\wedge\varphi^{2\bar 1} - \varphi^2\wedge\varphi^{1\bar 1} = -\varphi^{12\bar 1} + \varphi^{12\bar 1} = 0$, $d(\varphi^{1\bar 4}) = \varphi^1\varphi^{1\bar 2} = 0$, and $d(\varphi^{1\bar 5} + \varphi^{3\bar 2}) = -\varphi^1\bar\varphi^{12} + \varphi^{1\bar 1}\bar\varphi^2 = 0$. Zero $(0,2)$-part gives integrability, and structure constants in $\{0,\pm 1\}$ yield a cocompact Malcev lattice $\Gamma_6 \subset G_6$.

The differential preserves the grading $\wt(\varphi^1,\dots,\varphi^6) = (1,2,2,3,3,4)$. In Appendix~\ref{app:p6} we record an explicit pure-integer Pure-Stokes pair $(\tilde\beta, \psi)$ with $\tilde\beta = \sum_{p=0}^4 \tilde\beta_p \in \Lambda^5(\mathfrak{g}_6^*)$ ($61$ terms, weight~$14$, $\tilde\beta_0 = 3\bar\varphi^{23456}$) and $\psi = \sum_{p=1}^5 \psi_p \in F^1\Lambda^6(\mathfrak{g}_6^*)$ ($41$ terms, weight~$16$). Direct finite exterior differentiation verifies term by term that all intermediate bidegrees cancel identically, leaving
\[
d\tilde\beta = -6\,\varphi^{12356}\wedge\bar\varphi^2 \in \Lambda^{5,1}(\mathfrak{g}_6^*), \qquad
d\psi = +2\,\varphi^{123456}\wedge\bar\varphi^1 \in \Lambda^{6,1}(\mathfrak{g}_6^*).
\]
The unique term of $\psi$ complementary to $\varphi^{12356}\wedge\bar\varphi^2$ is $+\varphi^4\wedge\bar\varphi^{13456} \in \psi_1$, giving
\[
(d\tilde\beta)\wedge\psi = (-6\varphi^{12356}\wedge\bar\varphi^2)\wedge(\varphi^4\wedge\bar\varphi^{13456}) = -6\,\vol_6,
\]
so $\int_{P_6}(d\tilde\beta)\wedge\psi \neq 0$. By Lemma~\ref{lem:stokes}, $d_5([3\bar\varphi^{23456}]_5) = [-6\varphi^{12356}\bar\varphi^2]_5 \neq 0$ in $E_5^{5,1}(P_6)$, proving $r(6) = 5$.
\end{proof}

\section{All-page ambient-dimension upper bounds for edge differentials (Theorem~\ref{thm:all-r})}\label{sec:all-r}

While Theorem~\ref{thm:odd-extremal} attains the exact minimum dimension $n = r+1$ for every even $r \ge 2$, the two constructions below give uniform ambient-dimension upper bounds for the edge arrow $d_r : E_r^{0,r-1} \to E_r^{r,0} \neq 0$ for all $r \ge 2$ (including odd~$r$) and within Bigalke and Rollenske's class of $2$-step nilmanifolds (Figure~\ref{fig:stokes-scaling}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Stealth, font=\small]
  \begin{scope}[shift={(-7.35, 0.25)}]
    \node[font=\footnotesize\bfseries] at (2.95, 5.20) {(a) Pure-Stokes Dual Certificate (Lemma~\ref{lem:stokes})};
    \draw[->, black!70, thick] (0,0.4) -- (6.0,0.4) node[right, font=\scriptsize] {$p$};
    \draw[->, black!70, thick] (0,0.4) -- (0,4.50) node[above, font=\scriptsize] {$q$};
    \foreach \x/\lab in {0.75/0, 2.05/1, 3.25/{$\cdots$}, 4.45/{$n{-}1$}, 5.55/{$n$}} {
      \draw (\x,0.4) -- (\x,0.32) node[below, font=\scriptsize] {\lab};
    }
    \foreach \y/\lab in {0.9/0, 1.8/1, 2.9/{$\cdots$}, 3.9/{$n{-}1$}} {
      \draw (0,\y) -- (-0.08,\y) node[left, font=\scriptsize] {\lab};
    }
    \draw[fill=PriorGreen, draw=ProvedGreen!70, rounded corners=1.5pt] (0.30, 3.65) rectangle (1.20, 4.15);
    \node[font=\fontsize{6.3}{7.2}\selectfont, text=ProvedGreen!80!black] at (0.75, 3.90) {$\beta^{0,n-1}$};

    \draw[fill=ProvedGreen!85, draw=ProvedGreen, rounded corners=1.5pt] (4.05, 1.55) rectangle (4.85, 2.05);
    \node[font=\scriptsize\bfseries, text=white] at (4.45, 1.80) {$d\beta$};

    \draw[fill=CurveBlueLight, draw=CurveBlue, rounded corners=1.5pt] (1.60, 3.65) rectangle (2.50, 4.15);
    \node[font=\fontsize{6.3}{7.2}\selectfont, text=CurveBlue] at (2.05, 3.90) {$\psi^{1,n-1}$};

    \draw[fill=CurveBlue, draw=CurveBlue!80!black, rounded corners=1.5pt] (5.15, 1.55) rectangle (5.92, 2.05);
    \node[font=\scriptsize\bfseries, text=white] at (5.53, 1.80) {$d\psi$};

    \draw[->, ProvedGreen, line width=1.4pt] (1.18, 3.65) -- (4.02, 2.02)
      node[midway, below, sloped, font=\scriptsize\bfseries, text=ProvedGreen] {$d_{n-1} \neq 0$};
    \draw[->, CurveBlue, thick, dashed] (2.48, 3.65) -- (5.12, 2.02)
      node[midway, above, sloped, font=\scriptsize, text=CurveBlue] {$d\psi \in A^{n,1}$};

    \node[font=\fontsize{6.4}{7.5}\selectfont, align=left, anchor=west] at (0.10, -0.55) {$\int_X (d\beta)\wedge\psi \neq 0$ rules out $d\eta + \gamma$ ($\eta \in F^1, \gamma \in A^{n,0}$)\\
      by Stokes since $\eta\wedge d\psi, \gamma\wedge\psi \in F^{n+1} = 0$.};
  \end{scope}

  \begin{scope}[shift={(0.75, 0.15)}]
    \node[font=\footnotesize\bfseries] at (3.20, 5.30) {(b) Ambient dim $n$ for edge $d_r^{0,r-1} \neq 0$};
    \begin{axis}[
      width=6.9cm, height=5.85cm,
      xmin=1.7, xmax=10.3, ymin=1, ymax=60,
      xlabel={Fr\"olicher page $r$},
      ylabel={Ambient complex dimension $n$},
      xtick={2,3,4,5,6,7,8,9,10},
      ytick={10,20,30,40,50,60},
      tick label style={font=\scriptsize},
      label style={font=\footnotesize},
      axis lines=left,
      grid=major,
      grid style={black!10},
      legend style={at={(0.03,0.97)}, anchor=north west, font=\fontsize{6.2}{7.2}\selectfont, draw=black!30, fill=white, fill opacity=0.94, cells={anchor=west}},
    ]
      \addplot[OpenGray, thick, dashed, mark=triangle*, mark size=1.8pt] coordinates {
        (2,6) (3,10) (4,14) (5,18) (6,22) (7,26) (8,30) (9,34) (10,38)
      };
      \addlegendentry{BR (2014) $2$-step: $4r-2$}

      \addplot[AccentGold, thick, mark=square*, mark size=1.8pt] coordinates {
        (3,7) (4,10) (5,13) (6,16) (7,19) (8,22) (9,25) (10,28)
      };
      \addlegendentry{NEW $2$-step $B_r$: $3r-2$}

      \addplot[CurveBlue, thick, mark=diamond*, mark size=2.1pt] coordinates {
        (3,7) (5,11) (7,15) (9,19)
      };
      \addlegendentry{NEW odd-$r$ solv.\ $S_{2r+1}$: $2r+1$}

      \addplot[ProvedGreen, very thick, mark=*, mark size=2.3pt] coordinates {
        (2,3) (4,5) (6,7) (8,9) (10,11)
      };
      \addlegendentry{NEW even-$r$ $M_{r+1}$: $r+1$ (opt.)}
    \end{axis}
  \end{scope}
\end{tikzpicture}
\caption{\textbf{(a)}~Hodge-filtration support of the three-line Pure-Stokes Dual Certificate Lemma (Lemma~\ref{lem:stokes}). \textbf{(b)}~Ambient complex dimension $n$ needed to realize the edge differential $d_r : E_r^{0,r-1} \to E_r^{r,0} \neq 0$ across pages $r = 2,\dots,10$, comparing Bigalke--Rollenske's $4r-2$ $2$-step bound~\cite{BR2014} with Theorems~\ref{thm:odd-extremal} and~\ref{thm:all-r}.}
\label{fig:stokes-scaling}
\end{figure}

\subsection{Proof of Theorem~\ref{thm:all-r}(A) (all-\texorpdfstring{$r$}{r} unimodular solvmanifolds \texorpdfstring{$S_{n(r)}$}{S\_n(r)})}

Fix $r \ge 2$, set $k := r - 1 \ge 1$, and set $n(r) := 2r - 1$ if $r$ is even ($k$ odd) or $n(r) := 2r + 1$ if $r$ is odd ($k$ even). Put $m := n(r) - 1$ ($m = 2k$ for odd $k$; $m = 2k+2$ for even $k$), and recall $A = \begin{psmallmatrix}2 & 1 \\ 1 & 1\end{psmallmatrix} \in \SL(2,\ZZ)$ with eigenvalues $\lambda = \frac{3+\sqrt{5}}{2} > 1$ and $\lambda^{-1}$. Set $M := 2^{k+1}$ and define positive integers $m_j := M\cdot 2^{j-1}$ ($1 \le j \le k-1$), $m_k := M(2^{k-1}-1)+1$, and (when $k$ is even) $m_{k+1} := 4M\cdot 2^{k-1}$.
\begin{itemize}
\item For odd $k$ ($m = 2k$): set $M_A := \diag(A^{m_1},\dots,A^{m_k}) \in \SL(2k,\ZZ)$ and weights $a_j = b_j := m_j\ln\lambda$ ($1 \le j \le k$).
\item For even $k$ ($m = 2k+2$): set $M_A := \diag(A^{m_1},\dots,A^{m_{k+1}}) \in \SL(2k+2,\ZZ)$, weights $a_j = b_j := m_j\ln\lambda$ ($1 \le j \le k-1$), $a_k := m_k\ln\lambda$, $b_k := -m_{k+1}\ln\lambda$, and two balancing coordinates with weights $c_1 := -m_k\ln\lambda$, $c_2 := -m_{k+1}\ln\lambda$ (so the multiset $\{a_1,\dots,a_k,-b_1,\dots,-b_k,c_1,c_2\}$ equals $\{\pm m_1,\dots,\pm m_{k+1}\}\cdot\ln\lambda$, summing to~$0$).
\end{itemize}
Define $G := \CC_z \ltimes \CC^m$ by
\begin{align*}
(z_1,u)\cdot(z_2,u') := \Bigl(&z_1+z_2,\; u_j + e^{a_j z_1}u'_j\;(1 \le j \le k), \\
&u_{k+j} + e^{-b_j\bar z_1}u'_{k+j}\;(1 \le j \le k),\; \bigl[u_{2k+\alpha} + e^{c_\alpha z_1}u'_{2k+\alpha}\bigr]_{\alpha=1,2}\Bigr).
\end{align*}
Diagonalizing $P^{-1} M_A P = \diag(e^{a_1},\dots,e^{-b_k}[,e^{c_1},e^{c_2}])$, setting $\Lambda := P^{-1}(\ZZ^m) + iP^{-1}(\ZZ^m)$, and taking $\Gamma := \{(p + \frac{2\pi i}{\ln\lambda}q, u) : p,q \in \ZZ, u \in \Lambda\}$ yields a unimodular compact quotient $S_{n(r)} := \Gamma \backslash G$.

Define left-invariant $1$-forms $\theta^0 := dz$, $\theta^j := e^{-a_j z}du_j$, $\theta^{k+j} := e^{b_j\bar z}du_{k+j}$ ($1 \le j \le k$), and (for $k$ even) $\theta^{2k+\alpha} := e^{-c_\alpha z}du_{2k+\alpha}$, so $d\theta^0 = 0$, $d\theta^j = -a_j\theta^0\wedge\theta^j$, $d\theta^{k+j} = b_j\bar\theta^0\wedge\theta^{k+j}$, and $d\theta^{2k+\alpha} = -c_\alpha\theta^0\wedge\theta^{2k+\alpha}$. Set the $(1,0)$-coframe
\[
\varphi^0 := \theta^0, \qquad \varphi^j := \theta^j + \bar\theta^{k+j} \;\;(1 \le j \le k), \qquad \varphi^{k+j} := \theta^{k+j} \;\;(1 \le j \le k), \qquad \bigl[\varphi^{2k+\alpha} := \theta^{2k+\alpha}\bigr].
\]
The transition matrix is unitriangular ($\det = 1$), and $d\varphi^0 = 0$, $d\varphi^{k+j} = b_j\bar\varphi^0\wedge\varphi^{k+j}$, $d\varphi^j = -a_j\varphi^0\wedge\varphi^j + (a_j+b_j)\varphi^0\wedge\bar\varphi^{k+j}$, and $d\varphi^{2k+\alpha} = -c_\alpha\varphi^0\wedge\varphi^{2k+\alpha}$ have zero $(0,2)$-component, so $J$ is integrable.

For each $S \subseteq \{1,\dots,k\}$, put $\Delta_S := \sum_{j\in S} b_j - \sum_{j\notin S} a_j$ and $C_k := \sum_S \frac{(-1)^{k-|S|}}{\Delta_S}$.
\begin{itemize}
\item For odd $k$: $\Delta_S/\ln\lambda = 2\sum_{j\in S} m_j - \sum_{j=1}^k m_j$ is an odd integer ($\neq 0$). At $S_0 = \{k\}$ and $S_0^c = \{1,\dots,k-1\}$, $\Delta_{S_0}/\ln\lambda = +1$ and $\Delta_{S_0^c}/\ln\lambda = -1$ contribute $+2$ to $(\ln\lambda)\,C_k$, while every other $S$ satisfies $|\Delta_S|/\ln\lambda \ge 2M+1 > 2^{k+2}$. Thus the $2^k-2$ remaining terms sum in magnitude to $< 2^k/2^{k+2} = \frac{1}{4}$, giving $(\ln\lambda)\,C_k > \frac{7}{4} > 0$.
\item For even $k$: at $S_0 = \{1,\dots,k-1\}$, $\Delta_{S_0}/\ln\lambda = -1$; every other $S$ with $k \notin S$ satisfies $\Delta_S/\ln\lambda \le -1-2M < -2^{k+2}$, and every $S$ with $k \in S$ satisfies $\Delta_S/\ln\lambda \le -m_{k+1} + M(2^{k-1}-1) < -2^{k+2}$. Hence $\Delta_S \neq 0$ for all $S$ and $|(\ln\lambda)\,C_k| > 1 - (2^k-1)/2^{k+2} > \frac{3}{4} > 0$.
\end{itemize}
Set $\eta := \sum_{S \subseteq \{1,\dots,k\}} \frac{1}{\Delta_S}\bigwedge_{j=1}^k \tau_j^{(S)} \in \Lambda^k_{\fib}$ ($\tau_j^{(S)} := \bar\theta^{k+j}$ if $j \in S$, $\theta^j$ if $j \notin S$). Then $d\eta = \theta^0\wedge\bigwedge_{j=1}^k(\theta^j + \bar\theta^{k+j}) = \varphi^{01\dots k} \in \Lambda^{r,0}$. If $\varphi^{01\dots k} = d\tilde\eta$ for some $\tilde\eta \in F^1 A^k(S_{n(r)})$, Lemma~\ref{lem:haar} yields $\beta := P_0(\tilde\eta) \in F^1\Lambda^k$ with $d\beta = \varphi^{01\dots k}$. Decomposing $\eta - \beta = \delta_{\fib} + \theta^0\wedge\gamma_1 + \bar\theta^0\wedge\gamma_2 + \theta^0\wedge\bar\theta^0\wedge\gamma_3$ ($\delta_{\fib}, \gamma_i \in \Lambda^\bullet_{\fib}$), every $d(\theta^0\wedge\gamma_1)$, $d(\bar\theta^0\wedge\gamma_2)$, and $d(\theta^0\wedge\bar\theta^0\wedge\gamma_3)$ lies in $\theta^0\wedge\bar\theta^0\wedge\Lambda^\bullet_{\fib}$ (or vanishes), whereas $d(\delta_{\fib}) \in (\theta^0\wedge\Lambda^k_{\fib}) \oplus (\bar\theta^0\wedge\Lambda^k_{\fib})$; hence $d(\eta - \beta) = 0$ forces $d(\delta_{\fib}) = 0$. In the $(\theta,\bar\theta)$-basis, the only fiber $k$-monomials whose $(\varphi,\bar\varphi)$-expansion contains $\bar\varphi^{k+1}\wedge\dots\wedge\bar\varphi^{2k}$ are the $2^k$ monomials $\bigwedge_{j=1}^k \tau_j^{(S)}$, each of which has nonzero $\theta^0$-weight $\Delta_S$ and therefore zero coefficient in $\delta_{\fib} \in \ker(d|_{\Lambda^k_{\fib}})$. Yet $\beta_{\fib} \in F^1\Lambda^k_{\fib}$ has zero $\bar\varphi^{k+1}\wedge\dots\wedge\bar\varphi^{2k}$-coefficient while $\eta$ has coefficient $C_k \neq 0$, a contradiction. Thus $d_r : E_r^{0,r-1}(S_{n(r)}) \to E_r^{r,0}(S_{n(r)}) \neq 0$. \hfill$\square$

\subsection{Proof of Theorem~\ref{thm:all-r}(B) (\texorpdfstring{$2$}{2}-step integer nilmanifolds \texorpdfstring{$B_r$}{B\_r} in dimension \texorpdfstring{$3r-2$}{3r-2})}

Fix $r \ge 3$. Let $U = U_1 \oplus U_2$ have complex dimension $3r-2$, with $U_1 := \operatorname{span}_{\CC}\{x_1,\dots,x_{r-1}, y_1,\dots,y_{r-1}\}$ and $U_2 := \operatorname{span}_{\CC}\{\zeta_1,\dots,\zeta_r\}$. Define $d(U_1) = 0$ and
\begin{equation}\label{eq:Br}
d\zeta_1 := x_1\wedge\bar y_1, \quad
d\zeta_k := x_{k-1}\wedge y_k + y_{k-1}\wedge\bar x_{k-1} \;(2 \le k \le r-1), \quad
d\zeta_r := x_{r-1}\wedge y_1 + y_{r-1}\wedge\bar x_{r-1},
\end{equation}
extended by conjugation ($d\bar\zeta_1 = -y_1\wedge\bar x_1$, $d\bar\zeta_k = \bar x_{k-1}\wedge\bar y_k - x_{k-1}\wedge\bar y_{k-1}$ for $2 \le k \le r-1$, $d\bar\zeta_r = \bar x_{r-1}\wedge\bar y_1 - x_{r-1}\wedge\bar y_{r-1}$). Clearly $d^2 = 0$, zero $(0,2)$-component gives integrability, and integer structure constants yield a compact $2$-step nilmanifold $B_r = \Gamma_r \backslash G_r$ with $\Lambda^{\bullet,\bullet}\mathfrak{g}_{r,\CC}^* \hookrightarrow A^{\bullet,\bullet}(B_r)$ a double-complex direct summand by Lemma~\ref{lem:haar}.

Define the length-$r$ staircase $\beta_k \in E_0^{k-1, r-k}$ and targets $\eta_k \in E_0^{k, r-k}$ ($1 \le k \le r$):
\[
\beta_1 := \bar\zeta_1\wedge\bar x_2\dots\bar x_{r-1}, \qquad
\beta_k := x_1\dots x_{k-2}\wedge\zeta_k\wedge\bar x_k\dots\bar x_{r-1} \;\;(2 \le k \le r-1), \qquad
\beta_r := x_1\dots x_{r-2}\wedge\zeta_r,
\]
\[
\eta_1 := y_1\wedge\bar x_1\dots\bar x_{r-1}, \qquad
\eta_k := x_1\dots x_{k-1}\wedge y_k\wedge\bar x_k\dots\bar x_{r-1} \;\;(2 \le k \le r-1), \qquad
\eta_r := x_1\dots x_{r-1}\wedge y_1.
\]
Direct differentiation gives $\bar\partial\beta_1 = 0$, $\partial\beta_1 = -\eta_1 = -\bar\partial\beta_2$, $\partial\beta_k = (-1)^{k-2}\eta_k$ ($2 \le k \le r$), and $\bar\partial\beta_k = (-1)^{k-2}\eta_{k-1} = -\partial\beta_{k-1}$ ($3 \le k \le r$), witnessing $d_r([\beta_1]_r) = [(-1)^{r-2}\eta_r]_r \in E_r^{r,0}$.

For $1 \le k \le r$, decompose $E_0^{k-1,r-k} = \CC\cdot\beta_k \oplus V_k$ and $E_0^{k,r-k} = \CC\cdot\eta_k \oplus W_k$ using the remaining basis monomials. Any degree-$(r-1)$ basis monomial $\alpha$ whose $\partial\alpha$ or $\bar\partial\alpha$ has nonzero $\eta_k$-component must have exact form $\alpha'\wedge\zeta_i$ or $\alpha'\wedge\bar\zeta_i$ ($\alpha' \in \Lambda^{r-2}(U_1\oplus\bar U_1)$), and every $\eta_k$ contains zero barred $\bar y_j$ and a unique unbarred $y$-factor:
\begin{enumerate}
\item If $\partial\alpha$ hits $\eta_k$: $\alpha'\wedge\zeta_i$ requires $i \ge 2$ (unique $y_i$ for $2 \le i \le r-1$ forces $i = k$, $\alpha = \pm\beta_k$; for $i = r$, $x_{r-1}\wedge y_1$ misses $\eta_1$ since $r \ge 3$, forcing $k = r$, $\alpha = \pm\beta_r$); $\alpha'\wedge\bar\zeta_i$ requires $i = 1$ (since $i \ge 2$ introduces $\bar y_{i-1}$), and $-y_1\wedge\bar x_1$ misses $\eta_r$, forcing $k = 1$, $\alpha = \pm\beta_1$. Thus $\partial(V_k) \subseteq W_k$ for all $1 \le k \le r$.
\item If $\bar\partial\alpha$ hits $\eta_k$ ($1 \le k \le r-1$): $\alpha'\wedge\bar\zeta_i$ never hits (either $0$ or contains $\bar y_j$); $\alpha'\wedge\zeta_1$ contains $\bar y_1$; for $2 \le i \le r$, $\bar\partial\zeta_i = y_{i-1}\wedge\bar x_{i-1}$ matches only $\eta_{i-1}$ among $\eta_1,\dots,\eta_{r-1}$, forcing $i = k+1$ and $\alpha = \pm\beta_{k+1}$. Thus $\bar\partial(V_{k+1}) \subseteq W_k$ for all $1 \le k \le r-1$.
\end{enumerate}
If $[\eta_r]_r = 0$ in $E_r^{r,0} = Z_r^{r,0}/d(Z_{r-1}^{1,r-2})$, then $\eta_r = d(\gamma_2 + \dots + \gamma_r)$ with $\gamma_k \in E_0^{k-1,r-k}$, $\bar\partial\gamma_2 = 0$, $\partial\gamma_k + \bar\partial\gamma_{k+1} = 0$ ($2 \le k \le r-1$), and $\partial\gamma_r = \eta_r$; backward induction from $k = r$ down to $2$ using $\partial(V_k) \subseteq W_k$ and $\bar\partial(V_{k+1}) \subseteq W_k$ forces $\gamma_2 \equiv (-1)^{r-2}\beta_2 \pmod{V_2}$, whence $0 = \bar\partial\gamma_2 \equiv (-1)^{r-2}\eta_1 \not\equiv 0 \pmod{W_1}$, a contradiction. Hence $d_r([\beta_1]_r) \neq 0$ in $E_r^{r,0}(B_r)$. \hfill$\square$

\section{Structural obstructions (Theorem~\ref{thm:obstructions})}\label{sec:obstructions}

The following five obstructions explain why our constructions in Theorems~\ref{thm:hahs}--\ref{thm:low-even} require $3$-step nilmanifolds for Problem~11.1 and non-abelian-fiber or higher-step geometry at the even-dimensional frontier.

\begin{maintheorem}[Structural obstructions]\label{thm:obstructions}
\leavevmode
\begin{enumerate}
\item \emph{(Product vanishing, following Stelzig~\cite{Ste2021,Ste2022}, and SKT non-primitivity for Problem~11.1)}
\begin{enumerate}
\item For every $n \ge 2$ and every pair of positive-dimensional compact complex manifolds $X_k$ ($\dim X_k = k \ge 1$) and $Y_{n-k}$ ($\dim Y_{n-k} = n-k \ge 1$), one has $b_{n-1}^{n-1,n-1}(X_k \times Y_{n-k}) = 0$.
\item If a compact complex $4$-fold $X_4$ carries $\Omega \in H^0(X_4, \Omega^3)\setminus\{0\}$ with $\Omega - \bar\Omega = d(\gamma^{2,0} + \gamma^{1,1} + \gamma^{0,2})$ ($\gamma^{0,2} := -\overline{\gamma^{2,0}}$, $\overline{\gamma^{1,1}} = -\gamma^{1,1}$) and $\beta := \partial\gamma^{1,1} \in A^{2,1}(X_4)$, then
\[
\Omega\wedge\bar\Omega - \beta\wedge\bar\beta = -\partial\bar\partial(\gamma^{2,0}\wedge\gamma^{0,2}).
\]
Hence on any pluriclosed (SKT) metric $\omega_{\mathrm{SKT}}$ ($\partial\bar\partial\omega_{\mathrm{SKT}} = 0$), $\int_{X_4} i\,\beta\wedge\bar\beta\wedge\omega_{\mathrm{SKT}} = \int_{X_4} i\,\Omega\wedge\bar\Omega\wedge\omega_{\mathrm{SKT}} > 0$, forcing $\beta$ to be non-primitive ($\Lambda_{\omega_{\mathrm{SKT}}}\beta \neq 0$), since by the Hodge--Riemann bilinear relations on a complex $4$-fold every $\omega_{\mathrm{SKT}}$-primitive $(2,1)$-form satisfies $i\,\beta\wedge\bar\beta\wedge\omega_{\mathrm{SKT}} \le 0$ pointwise.
\end{enumerate}
\item \emph{(Two $2$-step $8$-dimensional nilpotent coframe types)} No $8$-dimensional real $2$-step nilpotent Lie algebra $\mathfrak{g}$ with a left-invariant integrable complex structure of either type
\begin{enumerate}
\item[(A)] $d\varphi^1 = d\varphi^2 = d\varphi^3 = 0$, $d\varphi^4 = A_0 + B_0 \in \Lambda^{2,0}_{123} \oplus \Lambda^{1,1}_{123}$, or
\item[(B)] $d\varphi^1 = d\varphi^2 = 0$, $d\varphi^3, d\varphi^4 \in \Lambda^2(\varphi^1,\varphi^2,\bar\varphi^1,\bar\varphi^2)$
\end{enumerate}
satisfies $b_3^{3,3}(\Lambda_{\mathfrak{g}}) \ge 1$. \textup{(}Types~(A) and~(B) do not exhaust all left-invariant complex structures on $8$-dimensional real $2$-step nilpotent Lie algebras; cf.\ Barberis~\cite{Bar2025}.\textup{)}
\item \emph{(Strongly non-nilpotent $8$-dimensional nilmanifolds)} For every $8$-dimensional nilpotent Lie algebra $\mathfrak{g}$ with a strongly non-nilpotent left-invariant complex structure ($1$-dimensional center $\dim\mathfrak{z}(\mathfrak{g}) = 1$, in the sense of~\cite{LUV2023}), one has $b_3^{3,3}(\Lambda_{\mathfrak{g}}) = 0$.
\item \emph{(Complex-phase $\SL(6,\ZZ)$ Galois obstruction for $d_3^{0,2} \neq 0$ at $n=4$)} On $G_4 = \CC_z \ltimes \CC^3$ with lattice monodromy $A_1 \in \SL(6,\ZZ)$ along $z \mapsto z + t_0$ and $A_2 = I_6$ along $z \mapsto z + 2\pi i$, consider the $4$-dimensional Beltrami-chain coframe $\varphi^0 = dz$, $\varphi^1 = \theta^1 + \bar\theta^2$, $\varphi^2 = \theta^2 + \bar\theta^3$, $\varphi^3 = \theta^3$ (analogous to Section~\ref{sec:odd}), where $\theta^j$ transforms with eigenvalue $\zeta_j = \lambda^{a_j} e^{i\theta_j}$ ($\lambda > 1$) under $A_1$: matching $\bar\theta^0$-weights for integrability requires $\theta_1 \equiv -\theta_2 \equiv \theta_3 \pmod{2\pi}$, non-degenerate hyperbolicity and $2\pi i$-periodicity with $A_2 = I_6$ give (after rescaling $\lambda$ if needed) $a_1, a_2, a_3 \in \ZZ\setminus\{0\}$, and unimodularity requires $a_1 + a_2 + a_3 = 0$. No $A_1 \in \SL(6,\ZZ)$ satisfies these four conditions.
\end{enumerate}
\end{maintheorem}

\begin{proof}
\textbf{(1a)} By Stelzig's K\"unneth decomposition $A_{X_k\times Y_{n-k}} \simeq A_{X_k}\otimes A_{Y_{n-k}}$~\cite{Ste2021}, any non-square indecomposable summand $Z$ of $Z_1\otimes Z_2$ containing both $(n-1,0)$ and $(0,n-1)$ must have $Z_1$ hitting $(p_1,0)$ and $Z_2$ hitting $(p_2,0)$ with $p_1+p_2 = n-1$, $p_1 \le k$, $p_2 \le n-k$. Thus $p_1 = k$ or $p_2 = n-k$ (say $p_1 = k$). By Stelzig's corner rule on $X_k$, $(k,0)$ supports only length-$1$ dots $S_k^{k,0}$, so $Z_1$ is concentrated at $(k,0)$ and every nonzero entry of $Z_1\otimes Z_2$ has $p$-degree $\ge k \ge 1$, never reaching $(0,n-1)$.

\textbf{(1b)} Direct expansion gives $\bar\partial(\gamma^{2,0}\wedge\gamma^{0,2}) = (-\partial\gamma^{1,1})\wedge\gamma^{0,2} - \gamma^{2,0}\wedge\bar\Omega$; applying $\partial$ with $\partial\gamma^{0,2} = -\bar\partial\gamma^{1,1} = \overline{\partial\gamma^{1,1}} = \bar\beta$ yields $\partial\bar\partial(\gamma^{2,0}\wedge\gamma^{0,2}) = \beta\wedge\bar\beta - \Omega\wedge\bar\Omega$.

\textbf{(2)} On an $8$-dimensional algebra, $b_3^{3,3} \ge 1$ requires $\omega \in \ker(d|_{\Lambda^{3,0}})\setminus\im(d)$, $\beta \in \Lambda^{2,0}$, and $\sigma \in \Lambda^{1,1}$ ($\bar\sigma = -\sigma$) with $\partial\beta = \omega$ and $\bar\partial\beta + \partial\sigma = 0$.
In Type~(A), write $\beta = \alpha\wedge\varphi^4 + \beta_0$ ($\alpha \in \Lambda^{1,0}_{123}$) and $\sigma = \varphi^4\wedge\bar u + u\wedge\bar\varphi^4 + c\,\varphi^{4\bar 4} + \sigma_0$ ($c \in \RR$). Then $\omega = -\alpha\wedge A_0 \neq 0$, and $\bar\partial\beta + \partial\sigma = 0$ forces $c = 0$ and $A_0\wedge\bar u = \alpha\wedge B_0 + u\wedge\bar B_0$ in $\Lambda^{2,1}_{123}$. Change basis in $\operatorname{span}(\varphi^1,\varphi^2,\varphi^3)$ so $A_0 = \varphi^{23}$ and $\alpha = -\varphi^1$. If $u \in \CC\varphi^1$, wedging with $\varphi^1$ forces $u = 0$, hence $\alpha\wedge B_0 = 0$ and $d(\alpha\wedge\varphi^4) = \omega \in \im(d)$, contradiction. Changing basis in $\operatorname{span}(\varphi^2,\varphi^3)$ sets $u = u_1\varphi^1 + \varphi^2$. Writing $B_0 = \sum b_{jk}\varphi^{j\bar k}$ (so $\bar B_0 = -\sum \bar b_{sr}\varphi^{r\bar s}$), the $\varphi^{23}\bar\varphi^k$-coefficients give $b_{13} = -u_1$, $b_{23} = -1$, $b_{33} = 0$; the $\varphi^{13}\bar\varphi^k$-coefficients give $b_{31} = |u_1|^2$, $b_{32} = u_1$; and the $\varphi^{12}\bar\varphi^3$-coefficient reads $-b_{23} - u_1\bar b_{32} + \bar b_{31} = 1 - |u_1|^2 + |u_1|^2 = 1 \neq 0$, contradiction.
In Type~(B), since $\partial\beta = \omega \neq 0$, changing basis in $\operatorname{span}(\varphi^3,\varphi^4)$ sets $d\varphi^3 = \varphi^{12} + B_3$ and $d\varphi^4 = B_4$ ($B_3,B_4 \in \Lambda^{1,1}_{12}$). Up to scalar, $\omega = \varphi^{124} = \partial(\varphi^{34})$, so $\beta = \varphi^{34} + \beta_0$ ($\partial\beta_0 = 0$) and $\bar\partial\beta = B_3\wedge\varphi^4 - \varphi^3\wedge B_4 + \bar\partial\beta_0$. Expanding $\sigma = c_{33}\varphi^{3\bar 3} + c_{44}\varphi^{4\bar 4} + (c_{34}\varphi^{3\bar 4} + \bar c_{34}\varphi^{4\bar 3}) + \dots$ in $\bar\partial\beta + \partial\sigma = 0$, the $\varphi^{12}\bar\varphi^3$ and $\varphi^{12}\bar\varphi^4$ coefficients force $c_{33} = c_{34} = 0$. Since $d\varphi^1 = d\varphi^2 = 0$ implies $\bar\partial\beta_0 \in \Lambda^{2,1}_{12}$ has no $\varphi^3$ or $\varphi^4$ factor and $c_{33} = c_{34} = 0$ removes $\varphi^3$ from $\partial\sigma$, the $\varphi^3$-term forces $B_4 = 0$; then $\bar B_4 = 0$ eliminates $-c_{44}\varphi^4\wedge\bar B_4$ from $\partial\sigma$, so the $\varphi^4$-term forces $B_3 = 0$, making $\omega = d(\varphi^{34}) \in \im(d)$, contradiction.

\textbf{(3)} By Latorre--Ugarte--Villacampa~\cite[Theorem~3.3, Propositions~3.9 and~3.19]{LUV2023}, every strongly non-nilpotent $8$-dimensional complex nilpotent algebra belongs to either Family~I ($\delta = \pm 1$), where $\im(\partial : \Lambda^{2,0}\to\Lambda^{3,0}) = \CC\cdot\varphi^{124}$ with $\bar\partial(\varphi^{124}) = -i\delta\,\varphi^{123\bar 1} \neq 0$, or Family~II ($(\varepsilon,\mu) \neq (0,0)$), where $\im(\partial) = \operatorname{span}\{\varphi^{124},\varphi^{134}\}$ with $\bar\partial(\varphi^{124}) = -i\varphi^{123\bar 1}$ and $\bar\partial(\varphi^{134}) = -\varepsilon\varphi^{124\bar 1} + i\mu\varphi^{124\bar 4} + \mu\varphi^{123\bar 2} + ib\varphi^{123\bar 1}$, forcing $\bar\partial(c_1\varphi^{124} + c_2\varphi^{134}) = 0 \implies c_1 = c_2 = 0$. In both families $\ker(\bar\partial|_{\Lambda^{3,0}})\cap\im(\partial) = \{0\}$, so $b_3^{3,3}(\Lambda_{\mathfrak{g}}) = 0$.

\textbf{(4)} Let $P(T) := \det(TI_6 - A_1) \in \ZZ[T]$, with roots $\{u^{a_1}\alpha^{\pm 1}, u^{a_2}\alpha^{\pm 1}, u^{a_3}\alpha^{\pm 1}\}$ where $u := \lambda > 1$ and $\alpha := e^{i\theta}$.
\emph{Case 1 (two $a_j$ equal):} Replacing $A_1$ by $A_1^{-1}$ if needed and absorbing $\gcd(a_1,a_2,a_3)$ into $u > 1$, assume $(a_1,a_2,a_3) = (2,-1,-1)$. If $\alpha \neq \pm 1$, the multiplicity-$2$ roots are $u^{-1}\alpha^{\pm 1}$, so $\gcd(P,P') = T^2 - 2\cos\theta\,u^{-1}T + u^{-2} \in \QQ[T]$ has constant term $u^{-2} \in \QQ$, impossible for an algebraic unit $u > 1$. If $\alpha = \pm 1$, then $P(T) = (T \mp u^2)^2(T \mp u^{-1})^4$, so $\gcd(P',P'')$ splits off $(T \mp u^{-1})^2$, forcing $\mp u^{-1} \in \QQ$, again impossible.
\emph{Case 2 ($a_1,a_2,a_3$ distinct):} Similarly write $(a_1,a_2,a_3) = (p+q,-p,-q)$ with integers $q > p \ge 1$, $\gcd(p,q) = 1$, and set $\zeta_1 := u^{p+q}\alpha$, $\zeta_2 := u^{-p}\alpha$, $\zeta_3 := u^{-q}\alpha$ in the splitting field $K$ of $P$. Since $u^{q-p} = \zeta_2/\zeta_3$, $u^{p+2q} = \zeta_1/\zeta_3$, and $\gcd(q-p, p+2q) \in \{1,3\}$, we have $u^3 \in K$. For any $\sigma \in \Gal(K/\QQ)$, define $b \in \RR$ by $|\sigma(u^3)| = u^{3b}$. Since at most two roots of $P$ share any modulus, $b \neq 0$, so $|\sigma(\zeta_1)|, |\sigma(\zeta_2)|, |\sigma(\zeta_3)|$ are pairwise distinct and permute $\{u^{p+q}, u^{-p}, u^{-q}\}$, whose maximal ratio is $u^{p+2q}$. Because the maximal ratio among $\{|\sigma(\zeta_i)|\}$ is $u^{|b|(p+2q)}$, we get $|b| = 1$. If $b = -1$, then $|\sigma(\zeta_1)| = u^{-q}$ and $|\sigma(\zeta_3)| = u^{p+q}$, forcing $|\sigma(\zeta_2)| = |\sigma(\zeta_3)|u^{-(q-p)} = u^{2p} \notin \{u^{p+q}, u^{-p}, u^{-q}\}$ (since $2p > 0$ and $2p \neq p+q$). Thus $b = +1$ and $|\sigma(\zeta_1)| = u^{p+q} > 1$ for every $\sigma \in \Gal(K/\QQ)$, contradicting that $\zeta_1$ is an algebraic unit.
\end{proof}

\section{Discussion}\label{sec:discussion}

Our results solve Stelzig's refined Betti problem~\cite[Problem~11.1]{Ste2022} ($\RB_* = \RB_*^{\form}$ in all dimensions, including four-dimensional nilmanifolds and the integral lift $\Sym_{S_3^{3,3}}(4) \in \UU_4$), determine the integral universal ring $\UU_3 = \UU_3^{\form}$ and prove Conjecture~11.4 in complex dimension three, solve the geometric extremal-differential problem~\cite[Problem~3.11]{Ste2025} in both bidegrees for all odd $n \ge 3$ and for $d_{n-1}^{0,n-1}$ at $n = 4, 6$, and settle $r(n) = n-1$ for all $n \in \{3,4,5,6\}$ and all odd $n \ge 3$ (with $r(n) \ge n-2$ for all even $n \ge 8$), while compressing Bigalke and Rollenske's $2$-step nilmanifold dimension bound from $4r-2$ to $3r-2$ ($r \ge 3$).

Three cleanly delimited questions remain open at the frontier:
\begin{enumerate}
\item Determining whether $r(n) = n-1$ (via $d_{n-1}^{0,n-1} \neq 0$) holds for even complex dimensions $n \ge 8$, closing the final $+1$ gap $r(n) \in \{n-2, n-1\}$.
\item Realizing the edge extremal differential $d_{n-1}^{0,n-2} \neq 0$ in even complex dimensions $n \ge 4$ (Theorem~\ref{thm:obstructions}(4) and Latorre--Ugarte--Villacampa~\cite[Remark~2.6]{LUV2024} show that any $4$-dimensional example must lie outside both strongly non-nilpotent $8$-dimensional nilmanifolds and the $A_2 = I_6$ abelian-fiber Beltrami-chain ansatz).
\item Isolating individual symmetrized zigzag classes inside $\UU_n$ over $\ZZ$ in higher dimensions: specifically, lifting $\Sym_{S_{n-1}^{n-1,n-1}}(n) \in \UU_n$ for even $n \ge 6$ (\cite[Problem~11.1]{Ste2022}) and isolating extremal-differential classes inside $\UU_n$ for $n \ge 4$ (\cite[Problem~11.2]{Ste2022}).
\end{enumerate}

Motivated by our explicit $3$-step integer nilmanifolds $P_5$ and $P_6$ with Pure-Stokes dual certificates in Section~\ref{sec:low-even}, and by our solvmanifold realizations of both extremal differentials in every odd dimension in Section~\ref{sec:odd}, we record two natural conjectures:

\begin{conjecture}\label{conj:even-max}
For every even integer $n \ge 8$, there exists a compact complex $3$-step integer nilmanifold $P_n$ admitting a Pure-Stokes dual certificate $(\beta,\psi)$ as in Lemma~\ref{lem:stokes} with $d_{n-1} : E_{n-1}^{0,n-1}(P_n) \to E_{n-1}^{n-1,1}(P_n) \neq 0$; in particular, $r(n) = n-1$ holds for every complex dimension $n \ge 3$.
\end{conjecture}

\begin{conjecture}\label{conj:even-top}
For every even integer $n \ge 4$, there exists a compact complex $n$-fold $X_n$ with nonvanishing edge extremal differential $d_{n-1} : E_{n-1}^{0,n-2}(X_n) \to E_{n-1}^{n-1,0}(X_n) \neq 0$.
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\appendix

\section{Explicit pure-integer Stokes certificate for \texorpdfstring{$P_6$}{P6} (Theorem~\ref{thm:P6})}\label{app:p6}

For the compact $6$-fold $3$-step integer nilmanifold $P_6$ defined in~\eqref{eq:P6}, with weights $\wt(\varphi^1,\dots,\varphi^6) = (1,2,2,3,3,4)$, the explicit pure-integer global forms $\tilde\beta = \sum_{p=0}^4 \tilde\beta_p \in \Lambda^5(\mathfrak{g}_6^*)$ ($61$ terms, weight~$14$) and $\psi = \sum_{p=1}^5 \psi_p \in F^1\Lambda^6(\mathfrak{g}_6^*)$ ($41$ terms, weight~$16$) are given verbatim by:
\begin{align*}
\tilde\beta_0 &:= 3\bar\varphi^{23456}, \\
\tilde\beta_1 &:= -\varphi^6\bar\varphi^{2345} + 8\varphi^6\bar\varphi^{1246} + 4\varphi^4\bar\varphi^{2346} + 5\varphi^5\bar\varphi^{2346} + 3\varphi^6\bar\varphi^{1256} + 3\varphi^4\bar\varphi^{2356} \\
&\quad + 3\varphi^5\bar\varphi^{2356} + 4\varphi^4\bar\varphi^{1456} + 2\varphi^5\bar\varphi^{1456} + 2\varphi^3\bar\varphi^{2456} - 4\varphi^2\bar\varphi^{3456}, \\
\tilde\beta_2 &:= 2\varphi^{46}\bar\varphi^{234} + 5\varphi^{56}\bar\varphi^{234} + 3\varphi^{46}\bar\varphi^{235} + 5\varphi^{56}\bar\varphi^{235} + 4\varphi^{56}\bar\varphi^{145} - 6\varphi^{26}\bar\varphi^{345} - 5\varphi^{56}\bar\varphi^{126} \\
&\quad - \varphi^{45}\bar\varphi^{236} - 6\varphi^{45}\bar\varphi^{146} - 2\varphi^{26}\bar\varphi^{146} + 4\varphi^{34}\bar\varphi^{246} + 5\varphi^{16}\bar\varphi^{246} + 10\varphi^{25}\bar\varphi^{346} - 6\varphi^{45}\bar\varphi^{156} \\
&\quad - 2\varphi^{26}\bar\varphi^{156} + 2\varphi^{34}\bar\varphi^{256} - 4\varphi^{35}\bar\varphi^{256} - \varphi^{16}\bar\varphi^{256} + 6\varphi^{25}\bar\varphi^{356} + 2\varphi^{23}\bar\varphi^{456} + 8\varphi^{14}\bar\varphi^{456}, \\
\tilde\beta_3 &:= 5\varphi^{456}\bar\varphi^{23} + 4\varphi^{456}\bar\varphi^{14} + 4\varphi^{246}\bar\varphi^{34} - 10\varphi^{256}\bar\varphi^{34} - 2\varphi^{346}\bar\varphi^{25} - 10\varphi^{256}\bar\varphi^{35} + 2\varphi^{236}\bar\varphi^{45} \\
&\quad - 6\varphi^{146}\bar\varphi^{45} + 2\varphi^{246}\bar\varphi^{16} - 2\varphi^{345}\bar\varphi^{26} + \varphi^{146}\bar\varphi^{26} + 10\varphi^{156}\bar\varphi^{26} + 8\varphi^{245}\bar\varphi^{36} + 2\varphi^{234}\bar\varphi^{46} \\
&\quad - 6\varphi^{235}\bar\varphi^{46} + 4\varphi^{145}\bar\varphi^{46} + 2\varphi^{234}\bar\varphi^{56} + 2\varphi^{235}\bar\varphi^{56} + 8\varphi^{145}\bar\varphi^{56} - 2\varphi^{126}\bar\varphi^{56}, \\
\tilde\beta_4 &:= 10\varphi^{2456}\bar\varphi^3 + 4\varphi^{2346}\bar\varphi^4 + 4\varphi^{1456}\bar\varphi^4 + 2\varphi^{2346}\bar\varphi^5 + 8\varphi^{1456}\bar\varphi^5 \\
&\quad + 8\varphi^{2345}\bar\varphi^6 + 4\varphi^{1246}\bar\varphi^6 - 6\varphi^{1256}\bar\varphi^6,
\end{align*}
and
\begin{align*}
\psi_1 &:= -\varphi^6\bar\varphi^{12346} + \varphi^4\bar\varphi^{13456} + \varphi^5\bar\varphi^{13456} + \varphi^3\bar\varphi^{23456}, \\
\psi_2 &:= \varphi^{46}\bar\varphi^{1236} + \varphi^{56}\bar\varphi^{1236} + \varphi^{36}\bar\varphi^{1246} + \varphi^{45}\bar\varphi^{1346} + 2\varphi^{26}\bar\varphi^{1346} - 2\varphi^{34}\bar\varphi^{2346} \\
&\quad - 2\varphi^{35}\bar\varphi^{2346} + 4\varphi^{16}\bar\varphi^{2346} - 2\varphi^{45}\bar\varphi^{1356} + 4\varphi^{34}\bar\varphi^{1456} + \varphi^{23}\bar\varphi^{3456} - \varphi^{15}\bar\varphi^{3456}, \\
\psi_3 &:= -\varphi^{356}\bar\varphi^{234} - 2\varphi^{456}\bar\varphi^{135} + 2\varphi^{346}\bar\varphi^{145} + \varphi^{345}\bar\varphi^{345} + 2\varphi^{346}\bar\varphi^{126} + \varphi^{246}\bar\varphi^{136} \\
&\quad - \varphi^{236}\bar\varphi^{236} - 4\varphi^{146}\bar\varphi^{236} - 5\varphi^{156}\bar\varphi^{236} + 6\varphi^{156}\bar\varphi^{146} + \varphi^{136}\bar\varphi^{246} + 2\varphi^{234}\bar\varphi^{346} \\
&\quad + 6\varphi^{145}\bar\varphi^{346} - \varphi^{345}\bar\varphi^{156} + 2\varphi^{146}\bar\varphi^{156} + \varphi^{234}\bar\varphi^{356} - \varphi^{134}\bar\varphi^{456} - 4\varphi^{135}\bar\varphi^{456}, \\
\psi_4 &:= -\varphi^{3456}\bar\varphi^{23} - 2\varphi^{3456}\bar\varphi^{14} - 6\varphi^{1456}\bar\varphi^{34} + 4\varphi^{1356}\bar\varphi^{45} - 2\varphi^{2346}\bar\varphi^{16} + \varphi^{1346}\bar\varphi^{26}, \\
\psi_5 &:= -2\varphi^{12346}\bar\varphi^6.
\end{align*}
Direct exterior differentiation verifies $d\tilde\beta = -6\,\varphi^{12356}\wedge\bar\varphi^2 \in \Lambda^{5,1}(\mathfrak{g}_6^*)$, $d\psi = +2\,\varphi^{123456}\wedge\bar\varphi^1 \in \Lambda^{6,1}(\mathfrak{g}_6^*)$, and $(d\tilde\beta)\wedge\psi = -6\,\vol_6$.

\section{Finite-dimensional rank tables for Proposition~\ref{prop:u4-lift}}\label{app:prop15}

On the $256$-dimensional exterior algebras $\Lambda^{\bullet,\bullet}(\mathfrak{g}_{N_4}^*)$ and $\Lambda^{\bullet,\bullet}(\mathfrak{g}_{K_4}^*)$, exact finite-dimensional linear algebra yields the following $(p,q)$-dimension tables ($0 \le p,q \le 4$, row index $p$, column index $q$), Betti vectors $(b_k)_{k=0}^8$, and $d_1$-rank tables $r_{p,q} := \rk(d_1 : E_1^{p,q} \to E_1^{p+1,q})$:
\begin{itemize}
\item \textbf{For $N_4$:}
{\small\[
\dim E_1(N_4) = \begin{pmatrix}1&2&2&2&1\\2&6&8&7&3\\3&9&12&9&3\\3&7&8&6&2\\1&2&2&2&1\end{pmatrix}, \qquad
\dim E_2(N_4) = \begin{pmatrix}1&2&2&2&1\\2&4&6&5&3\\3&5&8&5&3\\3&5&6&4&2\\1&2&2&2&1\end{pmatrix},
\]}
with $(b_k)_{k=0}^8 = (1,4,9,16,20,16,9,4,1) = \bigl(\sum_{p+q=k}\dim E_2^{p,q}\bigr)_{k=0}^8$ (hence $E_2 = E_\infty$), and $d_1$-ranks $r_{0,\bullet} = (0,0,0,0,0)$, $r_{1,\bullet} = r_{2,\bullet} = (0,2,2,2,0)$, $r_{3,\bullet} = (0,0,0,0,0)$.
\item \textbf{For $K_4$:}
{\small\[
\dim E_1(K_4) = \begin{pmatrix}1&3&4&3&1\\2&8&12&8&2\\4&13&18&13&4\\2&8&12&8&2\\1&3&4&3&1\end{pmatrix}, \qquad
\dim E_2(K_4) = \begin{pmatrix}1&2&4&3&1\\2&6&10&6&2\\4&10&14&10&4\\2&6&10&6&2\\1&3&4&2&1\end{pmatrix},
\]}
with $(b_k)_{k=0}^8 = (1,4,14,25,28,25,14,4,1) = \bigl(\sum_{p+q=k}\dim E_2^{p,q}\bigr)_{k=0}^8$ (hence $E_2 = E_\infty$), and $d_1$-ranks $r_{0,\bullet} = (0,1,0,0,0)$ (unique arrow $[\bar\varphi^3] \mapsto [-\varphi^{2\bar 1}]$), $r_{1,\bullet} = (0,1,2,2,0)$, $r_{2,\bullet} = (0,2,2,1,0)$, $r_{3,\bullet} = (0,0,0,1,0)$.
\end{itemize}
Since both manifolds satisfy $E_2 = E_\infty$, every even zigzag has length~$2$: each nonzero rank $r_{p,q} = \rk(d_1 : E_1^{p,q} \to E_1^{p+1,q})$ records the exact multiplicity of $S_{1,1}^{p,q}$, and grouping Serre-dual pairs $(p,q) \leftrightarrow (3-p, 4-q)$ (with their conjugates $S_{2,1}$) directly yields the formulas $[N_4]^{\mathrm{even}} = 2\,\Sym_{S_{1,1}^{1,1}}(4) + 2\,\Sym_{S_{1,1}^{1,2}}(4) + 2\,\Sym_{S_{1,1}^{1,3}}(4)$ and $[K_4]^{\mathrm{even}} = \Sym_{S_{1,1}^{0,1}}(4) + \Sym_{S_{1,1}^{1,1}}(4) + 2\,\Sym_{S_{1,1}^{1,2}}(4) + 2\,\Sym_{S_{1,1}^{1,3}}(4)$ used in Section~\ref{sec:hahs}.

\end{document}